\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amssymb}
\usepackage[backref=page]{hyperref}
\usepackage{xcolor}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{mainthm}[lemma]{Theorem}
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{Remark}[lemma]{Remark}
\newtheorem{Corollary}[lemma]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\Comp}{\mathcal C}
\newcommand{\Err}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}{\mathbf1}
\newcommand{\pr}{\mathrm{prime}}
\newcommand{\proj}{\mathbb P}
\newcommand{\prim}{\mathrm{prim}}

\newcommand{\cond}{\mathfrak c}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sur}{\widetilde U}
\DeclareMathOperator{\lcm}{lcm}

\def\leq{\leqslant}

\def\le{\leqslant}
\def\ge{\geqslant}

\title{Primes of the form $a^2+b^6$}
\author[B. Huang]{Bingrong Huang}
\address{Data Science Institute and School of Mathematics, Shandong University, Jinan, Shandong 250100, China}
\email{brhuang@sdu.edu.cn}

\author[J. Li]{Jiangpeng Li}
\address{School of Mathematics, Shandong University, Jinan, Shandong 250100, China}
\email{jpli@mail.sdu.edu.cn}

\author[G. L\"u]{Guangshi L\"u}
\address{School of Mathematics, Shandong University, Jinan, Shandong 250100, China}
\email{gslv@sdu.edu.cn}

\author[Y. Wang]{Yiming Wang}
\address{School of Mathematics, Shandong University, Jinan, Shandong 250100, China}
\email{202311800@mail.sdu.edu.cn}

\author[Z. Wang]{Zhiwei Wang}
\address{School of Mathematics, Shandong University, Jinan, Shandong 250100, China}
\email{zhiwei.wang@sdu.edu.cn}


\begin{document}

\begin{abstract}
We prove that the number of primes in $(X,\,2X]$ of the form
$a^2+b^6$ with $a,b\in\mathbb{N}$, is of order $X^{2/3}/\log X$. As an application, we show that there are infinitely many elliptic curves over $\mathbb Q$ of prime discriminant.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{s:introduction}

The question of whether $n^2+1$ captures infinitely many prime
values goes back to Euler, which was also one of the four problems on primes singled out by Landau at the ICM in 1912. Despite considerable progress in the study of prime values represented by linear polynomials, this problem seems to be far
beyond the reach of current methods. One of the main difficulties
lies in the sparsity of the sequence, which contains only
$\asymp X^{1/2}$ integers up to $X$.
A natural way to approach this problem is to replace the constant
term by another variable, which increases the exponential density.  

The case $a^2+b^2$ with density $k=1$ is a famous theorem of Fermat and Euler. This polynomial is extensively studied later, see e.g. the work of  Fouvry--Iwaniec \cite{FoI}, Friedlander--Iwaniec \cite{FIcoordinates}, Green--Sawhney \cite{GreenSawhney},
Pratt \cite{Pratt}, and
Merikoski \cite{MerGaussian}.

The problem becomes considerably harder when the exponential density of polynomial is strictly smaller than 1.
In this derection, the first breakthrough  was achieved by Friedlander and
Iwaniec \cite{FI} in 1998. 
Using a new version of Bombieri's asymptotic sieve developed
in \cite{FIs}, they proved an asymptotic formula for the
number of primes of the form $a^2+b^4$, whose density is $3/4$. In 2001, Heath-Brown \cite{HBbinary} obtained an
asymptotic formula for primes represented by
$a^3+2b^3$, thereby reaching the exponential density $2/3$.
This was subsequently generalized to irreducible binary cubic
forms by Heath-Brown and Moroz \cite{HBMoroz}.

In 2017, Heath-Brown and Li \cite{HBL} refined the theorem of
Friedlander and Iwaniec by proving an asymptotic formula for
primes of the form $a^2+p^4$ with $p$ prime.
In 2022, Li \cite{LiSparse} obtained the correct order
for the number of prime values of $x^3+2y^3$ with
$x\asymp Y$ and $y\asymp Y^{1-\gamma}$ for any 
$0<\gamma<5/67$, whose exponential
density is $2/3-\gamma/3$.
In 2023, Merikoski \cite{Mer2} proved the correct
order for the number of primes represented by
$a^2+(b^2+1)^2$ and $a^2+(c^3+d^3)^2$, with $c,d>0$. 
For certain incomplete norm forms of degree $n$ in $n-k$
variables, Maynard \cite{Maynard} obtained asymptotic
formulas for prime values when $n\ge4k$ and, for a special
family, lower bounds of the correct order when $n\ge22k/7$.

In this paper, we are concerned with the  polynomial $a^2+b^6$.
Although this has the same exponential density
$2/3$ as $a^3+2b^3$, these two problems differ substantially in
their arithmetic structure. In the concluding discussion of
their 1997 announcement for the polynomial $a^2+b^4$, Friedlander and Iwaniec \cite{FIannouncement} wrote that 

``\textit{A more interesting extension would be the proof of the
	asymptotic formula, or even a lower bound of the expected
	order for primes of the form $a^2+b^6$.}"

``\textit{In the event that one can produce primes $a^2+b^6$ then this would have an interesting application to elliptic curves, since
	it is morally certain that trivial modifications would allow
	treatment of the polynomial $27a^2+b^6$, which is the negative
	of the discriminant of the elliptic curve $y^2=4x^3+b^2x+a$. One
	would thus deduce the existence of infinitely many elliptic
	curves over $\mathbb{Q}$ having prime discriminant.}"
\\
See also their monograph \emph{Opera de Cribro}
\cite[Section~21.5]{FIbook} and the introduction to the paper
of Heath-Brown and Li \cite{HBL}.

For this polynomial, Friedlander and Iwaniec \cite{FId} obtained an asymptotic
formula for the sum of $\tau_3(a^2+b^6)$ over coprime
integers $a,b$ with $a^2+b^6\le X$.
Combining this result with their illusory sieve \cite{FIill},
they obtained an asymptotic formula for primes of the form
$a^2+b^6$ under a hypothesis on exceptional Dirichlet
characters (See also \cite{FItemptation}).
Motivated by the same problem, Merikoski \cite{MerSpin}
established a cubic analogue of the Friedlander--Iwaniec
spin estimate for prime ideals.
Furthermore, he \cite{Mer}  obtained the expected order
for primes of the form $a^2+b^8$ under a similar hypothesis
on exceptional Dirichlet characters.

In this paper, we establish unconditionally  the expected order for primes of the form $a^2+b^6$,
as proposed by Friedlander and Iwaniec in
\cite{FIannouncement}. Let
\[
\Pi_6(X):=\#\{p\text{ prime}:X<p\leq 2X,\ p=a^2+b^6
\text{ for some }a,b\in\Z_{>0}\}.
\]
There are $\asymp X^{2/3}$ candidate pairs in this range.
Our main result is the following.

\begin{mainthm}\label{thm:main}
	For all sufficiently large $X$,
	\[
	\Pi_6(X)\asymp \frac{X^{2/3}}{\log X}.
	\]
	In particular, infinitely many primes are sums of a square and a
	positive sixth power.
\end{mainthm}

\begin{Remark}
	With more efforts, we may possibly obtain the asymptotic for $\Pi_6(X)$. Here we don't pursue this.
\end{Remark}

As observed by Friedlander and Iwaniec
\cite{FIannouncement} that we have mentioned above,  an interesting application of our method on Theorem \ref{thm:main} concerns elliptic curves of prime discriminant. 
In 1990, Brumer and McGuinness \cite{BM} predicted that the
number of elliptic curves over $\mathbb Q$ with minimal
discriminant $\pm p$, where $p<X$, is of order
$X^{5/6}/\log X$, assuming that the distribution of prime discriminants among
discriminants is that of prime numbers among all integers.
As noted by Mazur \cite{Mazur98} in his 1998
lectures, even the infinitude of elliptic curves over
$\mathbb Q$ of prime discriminant was then unknown.

With minor modifications of the argument for Theorem~\ref{thm:main}, we could show that the cardinality of primes $p\in (X,\,2X]$ of the form $p=27a^2+64b^6$ is also of order $X^{2/3}/\log X$.
As a consequence, we obtain the following result.

\begin{Corollary}\label{cor:elliptic}
	For all sufficiently large $X$, there are
	$\gg X^{2/3}/\log X$ primes $p\in(X,\,2X]$ for which
	there exists an elliptic curve over $\mathbb Q$ with
	minimal discriminant $-p$ and conductor $p$.
\end{Corollary}

\subsection{Some aspects of the proof.}

The upper bound in Theorem~\ref{thm:main} follows immediately from
Selberg's sieve. To establish the corresponding lower bound,
we combine sieve methods with estimates for bilinear forms
over the Gaussian integers. As in the work of Friedlander
and Iwaniec \cite[Sections~5--6]{FI}, an application of
Cauchy's inequality leads to a congruence modulo the determinant
of two primitive integral vectors. In our case, the congruence
is cubic. To reduce its modulus, we introduce a weight on variable $b$
based on averages over products of primes. This allows us to
extract a large cube factor from the determinant.

The use of products of primes in divisibility graphs was
suggested by Helfgott and
Radziwi{\l}{\l} \cite{HelfgottRadziwill}
and subsequently developed by Pilatte \cite{Pilatte}. 
Our argument in this paper is more closely related to the respective Type II estimates established by OpenAI \cite{OpenAIpredecessors} and by L\"{u}, Wang and Wu \cite[Section~4]{LWW}, 
where the introduced auxiliary weights ensures
that products of selected primes divide the determinants of
pairs of primitive integral vectors.

\subsection{Notation.}\label{ss:notation}
We identify $\mathbb{C}$ with $\R^2$ and $\Z[\ii]$ with $\Z^2$.
We write $z=x+\ii y$, $w=u+\ii v$, and $z_j=x_j+\ii y_j$,
with real coordinates. Thus
\[
 [z,w]=xv-yu,\qquad \Re(\bar z w)=xu+yv,
\]
where $[z,w]$ is the determinant with columns $z,w$.
An integral vector $z$ is primitive if $(x,y)=1$.

We write $\ee(t)=\exp(2\pi\ii t)$ and use $n\sim Y$ for
$Y\le n<2Y$.
Here $\omega(n)$ counts distinct prime divisors,
$\tau(n)$ counts positive divisors, and $P^-(n)$ is the least prime
factor, with $P^-(1)=\infty$.

\section{The sieve argument}\label{s:notation}

Following the sieve strategy of Friedlander and Iwaniec \cite{FIs},
we compare weighted values of $a^2+b^6$ with a normalized sequence
of primitive sums of two squares, whose prime asymptotic is known.
Assuming the bilinear estimate in Proposition~\ref{p:main}, we prove
the weighted prime lower bound in Proposition~\ref{p:weighted-primes}.

\subsection{The weighted sequences.}\label{ss:weighted-sequences}
Let $g_0\in C_c^\infty((1,2))$ be nonnegative and not identically zero.
We need a smooth nonnegative weight $W$ supported in the region
$1<|w|^2<2$, $v\asymp 1$, such that
$\sum_{j=0}^3 W(\ii^j w)=g_0(|w|^2)$.
For this purpose, choose a smooth function $\psi\ge0$ supported in
$(1/3,\infty)$ and positive on $[2/3,1]$, and let
\[
    W(w)=g_0(|w|^2)\frac{\psi(v/|w|)}
            {\sum_{j=0}^3\psi(\Im(\ii^jw)/|w|)}\quad(w\ne0),\qquad W(0)=0 .
\]
The denominator is positive since the largest of the four arguments
is at least $1/\sqrt2$. Let $F(u,v)=3v^2W(u+\ii v^3)$ for $v>0$
and extend it by zero for $v\le0$. 

In the pioneering work of Matom\"aki and Radziwi{\l}{\l} \cite{MR}, they constructed integers
having at least one prime factor in each of several disjoint
intervals. We impose a similar restriction on variable $b$ by introducing
a weight based on averages over products of primes.

Fix $0<\delta<1/200$ and set $\lambda=\delta/100$.
Let $h\ge1$ be an integer and $0<\nu<\omega<\lambda/4$.
Let $K,P_1,\ldots,P_h$ satisfy
\begin{equation}\label{eq:scales}
	\begin{gathered}
		X^\lambda\le K\le X^{\lambda+\nu},\qquad
		X^\omega\le P_i\le X^{\omega+\nu}\quad(1\le i\le h),\\
		S=K\prod_{i=1}^hP_i,\qquad
		X^{1/6-\delta/6}\le S\le X^{1/6-\delta/8}.
	\end{gathered}
\end{equation}
Let $\mathcal L_K$ be the set of all primes in $[K,2K)$.
For $1\le i\le h$, let $\mathcal P_i$ be a set of primes in
$[P_i,2P_i)$ with $\#\mathcal P_i\gg_h P_i/\log X$.
We assume that the sets $\mathcal P_i$ are pairwise disjoint.
For sufficiently large $X$, every prime in $\mathcal L_K$
exceeds every prime in $\bigcup_{i=1}^h\mathcal P_i$.
We choose $\ell$ uniformly at random from $\mathcal L_K$
and, for each $1\le i\le h$, choose $p_i$ uniformly at random
from $\mathcal P_i$. All these choices are independent.
For every such choice, the product $s=\ell p_1\cdots p_h$
satisfies $S\le s<2^{h+1}S$.

We equip each positive integer $b$ with the weight
\begin{equation}\label{eq:omega}
 \Omega(b)=
 \frac{1} {\#\mathcal L_K\,\#\mathcal P_1\cdots\#\mathcal P_h}
 \displaystyle\sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le h)\\
                         \ell p_1\cdots p_h\mid b}}
               \ell p_1\cdots p_h.
\end{equation}
An integer $b\ll X^{1/6}$ has only $O_\omega(1)$ prime divisors
$\ge X^\omega$. Since each admissible tuple contributes
$\ll (\log X)^{h+1}$ to $\Omega(b)$, we have
$\Omega(b)\ll (\log X)^{h+1}$.

For an arithmetic function $f$, define
\begin{align}
 \A(f)&=\sum_{\substack{a\in\Z,\ b\ge1\\(a,b)=1}}
        \Omega(b)F(a/X^{1/2},b/X^{1/6})f(a^2+b^6),\label{eq:A}\\
 \Comp(f)&= X^{-1/3}\sum_{\substack{w\in\Z[\ii]\\(u,v)=1}}
        W(w/X^{1/2})f(|w|^2),\label{eq:C}\\
 \Err(f)&=\A(f)-\Comp(f).\notag
\end{align}
The factor $X^{-1/3}$ normalizes the mass of the reference sequence
to be of order $X^{2/3}$. For each split rational prime the Gaussian
integers of that norm form two orbits under the action of the four
units. Summing $W$ over each orbit and applying the prime number
theorem modulo four, we obtain
\begin{equation}\label{eq:ref}
 \Comp(\ind_{\pr})=2X^{-1/3}\sum_{\substack{p\text{ prime}\\p\equiv1\bmod4}}g_0(p/X)
            =\left(\int_1^2 g_0(t)\dd t+o(1)\right)\frac{X^{2/3}}{\log X} .
\end{equation}

\subsection{The bilinear estimate.}
Let $D=X^\alpha$, $M=X/D$, where
\begin{equation}\label{eq:Drange}
             1/3+\delta\le\alpha\le1/2-\delta .
\end{equation}
Let $(a_z)_{z\in\Z[\ii]}$ and $(b_w)_{w\in\Z[\ii]}$ be complex
sequences supported on primitive vectors with $|z|^2\asymp D$ and
$|w|^2\asymp M$, respectively, and extended by zero elsewhere. Suppose
that $|a_z|,|b_w|\ll (\log X)^{O(1)}$. The sequences may depend on
the prime sets and the scales, but must be fixed before we sample
the primes. We assume that for every fixed $H>0$,
\begin{equation}\label{eq:SW}
 \bigg|\sum_{\substack{z\in\Z[\ii],\ z\equiv z_0\bmod q\\z/\sqrt D\in\mathcal R}}a_z\bigg|
                   \ll_H D (\log X)^{-H}
\end{equation}
uniformly for $q\le (\log X)^{H}$, all vector classes $z_0\bmod q$ and all
axis-parallel rectangles $\mathcal R$ in a fixed box containing the
scaled support.

\begin{prop}\label{p:main}
For each $0<\delta<1/200$ there exist $h,\omega,\nu$ such
that the first line of \eqref{eq:scales} implies the second.
For these parameters and the sequences $a_z,b_w$ specified above,
assume \eqref{eq:Drange} and \eqref{eq:SW}. Then for any real
$F\in C_c^\infty(\R\times(0,\infty))$ and any fixed $H>0$ we have
\begin{equation}\label{eq:BA}
 \biggl|\sum_{z,w\in\Z[\ii]} a_z b_w \sum_{b\ge1}
 \Omega(b) F(\Re(\bar z w)/X^{1/2},b/X^{1/6})\ind_{[z,w]=b^3}\biggr|
                     \ll_H X^{2/3} (\log X)^{-H}.
\end{equation}
This estimate holds uniformly in the scales and in the sets of primes
satisfying the stated size conditions. The implied constant may depend
on the fixed parameters, the supports, $F$, the bounds for the
coefficients and the constants in \eqref{eq:SW}.
\end{prop}

The bilinear estimate in Proposition~\ref{p:main} and the divisor
sum estimates in Proposition~\ref{p:I} yield the comparison in
Proposition~\ref{p:window}. Together with the sieve bounds, this
gives the weighted prime lower bound in Proposition~\ref{p:weighted-primes}.
For the use of divisor sums and bilinear estimates in the study of
primes, see Harman \cite{Harman}.

\subsection{Divisor sums.}\label{s:first}

Let $\varrho(d)=\#\{r\bmod d:r^2\equiv-1\bmod d\}$. We use the
unconditional Type~I estimate of Merikoski
\cite[Proposition~11]{Mer}.
For $k\in\{1,3\}$ let $Y=X^{1/(2k)}$ and take coefficients
$|\alpha_d|,|\lambda_b|\le1$ with $\lambda_b$ supported on positive
integers $b\asymp Y$. Let $\psi$ be a smooth function supported
in a fixed compact interval $I_0$ and write
\[
 \mathcal L_d(\psi,\lambda)=
 \sum_{\substack{a\in\Z,\, b\ge1\\(a,b)=1,\ d\mid a^2+b^{2k}}}
           \lambda_b\psi(a/X^{1/2})
 -\frac{X^{1/2}\varrho(d)}{d}\int_{\R}\psi(u)\dd u
                   \sum_{\substack{b\ge1\\(b,d)=1}}\lambda_b\frac{\varphi(b)}b .
\]
For every $\eta>0$ there is an integer $j\ge0$ such that
\begin{equation}\label{eq:typeIinput}
 \biggl|\sum_{d\sim Q}\alpha_d\mathcal L_d(\psi,\lambda)\biggr|
      \ll_{\eta,I_0} X^\eta (QX^{1/2}Y)^{1/2}\|\psi\|_{C^j}
                  \qquad (1\le Q\le X).
\end{equation}
To prove this for a fixed $\psi$, we apply Merikoski's proposition
with $m=a$,
$m_0=0$, $M=X^{1/2}$ and $\ell=b^k$, dividing the range
$\ell\asymp X^{1/2}$ into a bounded number of dyadic intervals
$\ell\sim L_0$. In his notation, $D=Q$ and
$(L_0+M)^{1/2}D^{1/2}L_0^{1/(2k)}\asymp(QX^{1/2}Y)^{1/2}$.
At this stage the implied constant may depend on $\psi$.
The conditions $(a,b^k)=1$ and $(a,b)=1$ are equivalent, and
$\varphi(b^k)/b^k=\varphi(b)/b$. Taking a smaller exponent in
Merikoski's bound allows us to absorb the logarithmic factors
into $X^\eta$.

For uniformity in $\psi$, we divide the sum on the left of
\eqref{eq:typeIinput} by $X^\eta(QX^{1/2}Y)^{1/2}$ before taking
absolute values. The resulting continuous linear functionals on
the Fr\'echet space of smooth functions supported in $I_0$ are
pointwise bounded as the coefficients, $Q$ and $X$ vary. Hence
they are equicontinuous by the Banach--Steinhaus theorem
\cite[Theorem~2.5]{Rudin}. Since the seminorms $\|\cdot\|_{C^j}$
defining the topology are increasing, a single $j$ suffices.

\begin{prop}\label{p:I}
Fix $\epsilon>0$ and let $D_0\le X^{2/3-\epsilon}$. Suppose that
$|c_d|+\|G_d\|_{C^8([1,2])}\le X^{o(1)}$ uniformly in $d$. For
\[
 f(n)=\sum_{\substack{d\mid n\\d\le D_0}}c_dG_d(n/X),
\]
we have, for some $c>0$,
\begin{equation}\label{eq:I}
 |\Err(f)|\ll X^{2/3-c}.
\end{equation}
If the sum defining $f$ is restricted to squarefree $d$, both
$\A(f)$ and $\Comp(f)$ equal
\begin{equation}\label{eq:Gamma}
 \frac{X^{2/3}}{\zeta(2)}
 \sum_{\substack{1\le d\le D_0\\\mu^2(d)=1}}c_d\Gamma(d)
        \iint_{\R^2} W(u+\ii v)G_d(u^2+v^2)\dd u\dd v + O(X^{2/3-c}),
\end{equation}
where
\[
 \Gamma(d)=\prod_{p\mid d}\frac{\varrho(p)}{p+1}.
\]
The exponent $c$ is uniform in the scales satisfying \eqref{eq:scales}
for fixed parameters and fixed $\epsilon$. We extend the products
of $G_d$ with the test weights by zero outside $1<n/X<2$, or outside
$1<u^2+v^2<2$ in the integral. The extension preserves the stated
smoothness since the test weights vanish near the boundary.
\end{prop}

\begin{proof}
We first evaluate $\A(f)$. Let $Y=X^{1/6}$
and define, for $v>0$,
\[
 V_d(u,v)=F(u,v)G_d(u^2+v^6),\qquad
 \Phi_d(v)=\int_{\R}V_d(u,v)\dd u.
\]
We extend these functions by zero for $v\le0$. The contribution
of $d$, apart from the factor $c_d$, is
\[
 \sum_{\substack{a\in\Z,\ b\ge1\\
                 (a,b)=1,\ d\mid a^2+b^6}}
       \Omega(b)V_d(a/X^{1/2},b/Y).
\]

To apply \eqref{eq:typeIinput}, we first separate the variables in
$V_d$. Choose a fixed box $I_0\times I_1$ of side $P$ containing
the support in its interior, with $I_1\subset(0,\infty)$. On
$\R\times I_1$ we have
\[
 V_d(u,v)=\psi_0(u)\sum_{m,n\in\Z}\widehat V_d(m,n)\ee((mu+nv)/P),
 \qquad
 |\widehat V_d(m,n)|\ll X^{o(1)}(1+|m|+|n|)^{-8}.
\]
Here $\psi_0$ is a smooth cutoff supported in $I_0$ and equal to
one on the projection of the support onto the first coordinate.
The bound follows by integrating by parts eight times in the
variable with the larger frequency in absolute value.

Take $\eta=\epsilon/8$ in \eqref{eq:typeIinput}, choosing an
order $j$ valid for both $k=1$ and $k=3$, and choose $\xi>0$
such that $j\xi<\epsilon/8$. For $|m|+|n|\le X^\xi$, apply
\eqref{eq:typeIinput} with $k=3$ on dyadic intervals
$Q\le D_0$, taking
\[
 \alpha_d=c_d\widehat V_d(m,n)\ind_{d\le D_0},\qquad
 \lambda_b=\Omega(b)\ee(nb/(PY))\ind_{b/Y\in I_1},\qquad
 \psi(u)=\psi_0(u)\ee(mu/P).
\]
By homogeneity we must multiply the right side of
\eqref{eq:typeIinput} by $\|\alpha\|_\infty\|\lambda\|_\infty$.
Since $\|\psi\|_{C^j}\ll(1+|m|)^j$, the sum of the errors over
these frequencies is
\[
 \ll X^{\eta+j\xi+o(1)}(D_0X^{1/2}Y)^{1/2}
 \le X^{2/3-\epsilon/4+o(1)},
\]
since $Y=X^{1/6}$ and $D_0\le X^{2/3-\epsilon}$.
The sum of the absolute values of the remaining Fourier coefficients
is $O(X^{-6\xi+o(1)})$ uniformly in $d$. By the divisor bound their
contribution to the original sum is $O(X^{2/3-6\xi+o(1)})$.
The same estimate holds for the main term since
$\sum_{1\le d\le D_0}\varrho(d)/d\ll X^{o(1)}$. Thus $\A(f)$ is given, up to an error of $O(X^{2/3-c})$, by
\[
 X^{2/3}\sum_{1\le d\le D_0}\frac{c_d\varrho(d)}{d}
     \frac1Y\sum_{\substack{b\ge1\\(b,d)=1}}\Omega(b)\frac{\varphi(b)}b\Phi_d(b/Y).
\]

It remains to evaluate the inner average. As in
\cite[pp.~1324--1325]{Mer}, for $1\le U\le X^{1/2}$ we have
\[
 \frac1U\sum_{\substack{r\ge1\\(r,d)=1}}\frac{\varphi(r)}r\Phi_d(r/U)
  =\frac{1}{\zeta(2)}\prod_{p\mid d}\frac p{p+1}
         \int_0^\infty\Phi_d(v)\dd v+O(X^{o(1)}/U).
\]
Indeed, expanding $\varphi(r)/r=\sum_{l\mid r}\mu(l)/l$ and
inverting $(r,d)=1$ gives a Riemann sum error
$\ll \|\Phi_d\|_{C^1}\tau(d)\log(2U)/U$. The density is
$(\varphi(d)/d)\sum_{\substack{l\ge1\\(l,d)=1}}\mu(l)/l^2$, with tail
$O(1/U)$ beyond $U$.

Expand \eqref{eq:omega} and write $b=sr$. The factor $s/Y$
is then $1/U$, with $U=Y/s\gg X^{\delta/8}$.
Only the terms with $(s,d)=1$ contribute.
The probability that $(s,d)>1$ is $O(X^{-\omega+o(1)})$ since
$d$ has $O_\omega(1)$ prime factors of size at least $X^\omega$.
Moreover, $\varphi(sr)/(sr)=\varphi(r)/r+O_h(X^{-\omega})$
uniformly in $r$. The preceding mean value formula therefore
evaluates the inner average, up to an error saving a fixed
power of $X$. Finally, the substitution $v\mapsto v^3$ and
the definition of $F$ give
\[
 \int_0^\infty\Phi_d(v)\dd v
   =\iint_{\R^2}W(u+\ii v)G_d(u^2+v^2)\dd u\dd v.
\]

For $\Comp(f)$, repeat the calculation with $Y=X^{1/2}$ and
$V_d(u,v)=W(u+\ii v)G_d(u^2+v^2)$.
The corresponding sum has the divisibility condition
$d\mid a^2+b^2$, weight $1$ in place of $\Omega(b)$,
and the factor $X^{-1/3}$ from \eqref{eq:C}.
For the low frequencies, the same Fourier argument using
\eqref{eq:typeIinput} with $k=1$ gives an error
\[
 \ll X^{-1/3+\eta+j\xi+o(1)}(D_0X)^{1/2}
 \le X^{1/2-\epsilon/4+o(1)}.
\]
The remaining Fourier coefficients contribute
$O(X^{2/3-6\xi+o(1)})$, as before. In the mean value formula
we take $U=Y$. Since $X^{-1/3}X^{1/2}Y=X^{2/3}$, this gives
the same main term as for $\A(f)$.
This proves \eqref{eq:I}.
For squarefree $d$ the Chinese remainder theorem gives
$\varrho(d)d^{-1}\prod_{p\mid d}p/(p+1)
=\Gamma(d)$, whence \eqref{eq:Gamma}.
\end{proof}

\subsection{Comparison for prescribed prime factors.}\label{s:transfer}

Fix $0<\zeta_0<1/1000$. We call $n$ rough if $P^-(n)>X^{\zeta_0}$.
We partition $(\zeta_0,2]$ into a fixed number of intervals, assigning
each common boundary point to just one of them. We prescribe the
number $k_j$ of prime factors $p$ with $(\log p)/\log X$ in the
$j$th interval.
Let $A(d)$ be the indicator of the squarefree rough integers with
these prescribed counts, restricted to an arbitrary subinterval of
the range $d\asymp D$. Let $C(m)$ be any sequence bounded by one
and supported on squarefree rough integers $m\asymp M$.

\begin{prop}\label{p:window}
Assume Proposition~\ref{p:main}, and let
\[
 f(n)=\sum_{\substack{d,m\ge1\\dm=n}}A(d)C(m).
\]
In the range \eqref{eq:Drange}, for every fixed $H>0$,
\begin{equation}\label{eq:window}
       |\Err(f)|\ll_H X^{2/3}(\log X)^{-H}.
\end{equation}
The implied constant may depend on $\zeta_0,\delta$ and the number
of intervals, but is uniform in the choice of the intervals.
\end{prop}

\begin{proof}
Write $\varphi_i(q)=\#(\Z[\ii]/q\Z[\ii])^\times$.
We first construct a nonnegative function $U_D$ supported on the
given interval for $d$, with sup norm and total variation
$\ll_{\zeta_0}(\log X)^{-1}$. For every invertible Gaussian class
$z_0\bmod q$ with $q\le (\log X)^{H}$ and every rectangle as
in \eqref{eq:SW}, we require
\begin{equation}\label{eq:density}
 \sum_{\substack{z\in\Z[\ii],\ z\equiv z_0\bmod q\\z/\sqrt D\in\mathcal R}}
          A(|z|^2)
   =\frac{1}{\varphi_i(q)}
        \iint_{(u,v)\in\sqrt D\mathcal R}U_D(u^2+v^2)\dd u\dd v +O_H(D(\log X)^{-H}).
\end{equation}
Every vector on the left is primitive since its norm is squarefree.
Moreover, roughness implies $(|z|^2,q)=1$ for large $X$, so only
invertible classes occur.

We may assume that the set in question is nonempty. Label the prime
factors in each interval and let $J=\prod_j k_j!$. The total number
of factors is positive and at most $2/\zeta_0$. We single out one
label and number the remaining labels $1,\ldots,r$.
For each label $j$, let $\mathcal Q_j$ consist of one fixed generator
of each of the two Gaussian prime ideals above every split rational
prime in the interval assigned to that label. We choose
$\pi_j\in\mathcal Q_j$ with pairwise distinct norms and let
$w=\pi_1\cdots\pi_r$, with the empty product equal to one.
For the last label we let $\pi$ run over all associates
of both Gaussian primes above each admissible split prime. If the
underlying rational primes are distinct, unique factorization shows
that each $z=w\pi$ occurs exactly $J$ times. Indeed, $|z|^2$ is
squarefree and rough, so only one prime above each split prime
occurs, and the unit is absorbed in $\pi$.

Let $\mathcal I_w$ consist of the real numbers $t$ in the prescribed
range for $d$ such that $t/|w|^2>X^{\zeta_0}$ and
$\log(t/|w|^2)/\log X$ lies in the interval assigned to the last
label. For the moment we allow the last prime to coincide with one
of those already chosen. Define
\begin{equation}\label{eq:UD}
 U_D(t)=\frac{4}{\pi J}
 \sum_{\substack{\pi_j\in\mathcal Q_j\ (1\le j\le r)\\
                 |\pi_j|^2\ne|\pi_k|^2\ (1\le j<k\le r)\\
                 w=\pi_1\cdots\pi_r,\ t\in\mathcal I_w}}
                   \frac1{|w|^2\,\log(t/|w|^2)} .
\end{equation}
The sum is over ordered choices of the factors of $w$.
If $\mathcal I_w$ is nonempty, then $|w|^2\ll DX^{-\zeta_0}$.
By Mertens' theorem the sum of the reciprocals of the primes in
$(X^{\zeta_0},2X]$ is $O_{\zeta_0}(1)$. Hence
\[
 \sum_{\substack{\pi_j\in\mathcal Q_j\ (1\le j\le r)\\
                 |\pi_j|^2\ne|\pi_k|^2\ (1\le j<k\le r)\\
                 w=\pi_1\cdots\pi_r,\ \mathcal I_w\ne\varnothing}}
          \frac1{|w|^2}\ll_{\zeta_0}1,
\]
even after allowing for the two choices of prime ideal. Each summand decreases on its interval
and vanishes outside it. Including the jumps at either end gives
the asserted bound for the total variation.

We apply Mitsui's prime number theorem \cite[p.~35]{Mitsui} in the
form given in \cite[Theorem 1.2.1]{Kai}. For $\mathbb Q(\ii)$ it
states that in a convex open subset of the disk of radius $Y$ centered
at the origin, the sum of
$\log(|\pi|^2)$ over prime elements in an invertible class modulo
$q$ equals the area times $4/(\pi\varphi_i(q))$, up to
$O_A(Y^2\exp(-c_A\sqrt{\log Y}))$. Indeed, the class number and
regulator are both one, and the unit group has order four.
Take $Y$ to be a sufficiently large constant times $\sqrt{D/|w|^2}$.
Since $Y\gg X^{\zeta_0/2}$, the norm $q^2$ of $(q)$ is less than
$(\log Y)^A$ for $q\le (\log X)^{H}$ and $A=2H+2$. The congruence
for $\pi$ is $\pi\equiv w^{-1}z_0\bmod q$. To count primes in
the required annulus, we intersect the rotated and scaled rectangle
with each of the two disks and subtract the resulting counts.
The perimeter bound gives $O(1+Y)$ lattice points on the boundary.
Partial summation removes $\log(|\pi|^2)$, and the change of variables
$z=w\pi$ multiplies area by $|w|^2$. The inert primes, repeated
primes and boundary points contribute $O_{\zeta_0}(1+Y)$ for each
tuple. Summing over the same tuples as above and using the reciprocal
bound gives $\ll_{\zeta_0}D X^{-\zeta_0/2}$ in all.
The same reciprocal bound gives a total error
of $O_H(D(\log X)^{-H})$ from Mitsui's theorem. This proves
\eqref{eq:density}.

To construct a weight with these averages, let
$Z=\exp((\log \log X)^2)$, $P_Z=\prod_{p\le Z}p$,
$\delta_p=\varphi_i(p)/p^2$ and $\Delta_Z=\prod_{p\le Z}\delta_p$.
Set
\begin{equation}\label{eq:zero}
 A^0(d)=\Delta_Z^{-1}U_D(d)\ind_{(d,P_Z)=1},\qquad
 a_z=\ind_{(x,y)=1}\big(A(|z|^2)-A^0(|z|^2)\big).
\end{equation}
Since $\delta_p\ge(1-1/p)^2$ we have
$\Delta_Z^{-1}\ll(\log Z)^2$, and hence
$\|A^0\|_\infty\ll_{\zeta_0}(\log \log X)^4/\log X$.
To verify \eqref{eq:SW}, observe that for fixed $H$ every prime
divisor of $q\le (\log X)^{H}$ is $\le Z$ once $X$ is large.
Both terms vanish on noninvertible classes. In an invertible class
we impose $(|z|^2,P_Z)=1$ for the primes $p\nmid q$ by the
Bonferroni inequalities of orders $j_0=\lfloor (\log X)^{1/5}\rfloor$
and $j_0+1$. The moduli are at most $q Z^{j_0+1}=X^{o(1)}$.
Both the number of squarefree products and the number of residue
classes for each product are at most $X^{o(1)}$. In the intersection
of a rectangle and a disk, the count in each vector class differs
from the area times its density by $O(1+\sqrt D)$. This follows by
counting unit cells in the rescaled region. Partial summation gives
the corresponding estimate with weight $U_D$.

The proportion of excluded classes modulo $p$ is $1-\delta_p$.
By the Chinese remainder theorem the difference of the two truncated
densities is at most
\[
 \frac{(1+\sum_{\substack{p\le Z\\p\text{ prime}}}(1-\delta_p))^{j_0+1}}{(j_0+1)!}
             \ll_{B_0} (\log X)^{-B_0}
\]
for every fixed $B_0$, since the sum is $O(1+\log\log Z)$.
The full density in the given class is
\[
 \frac1{q^2}\prod_{\substack{p\le Z\\p\nmid q}}\delta_p
   =\frac{\Delta_Z}{\varphi_i(q)} ,
\]
using $\varphi_i(p^k)=p^{2k}\delta_p$. Any remaining imprimitive
nonzero point has both coordinates divisible by some $p>Z$.
There are $\ll\sum_{\substack{Z<p\ll\sqrt D\\p\text{ prime}}} D/p^2\ll D/Z$ such points.
After multiplication by $\Delta_Z^{-1}$ the error is still
$O_H(D(\log X)^{-H})$ for every fixed $H$. Comparing with
\eqref{eq:density} proves \eqref{eq:SW}.

We now estimate the contribution of the centered sequence.
For primitive $w$, every divisor $d$ of $|w|^2$ corresponds to
a unique divisor of $w$ of norm $d$, up to units. Indeed, no
inert prime occurs, at most one of each pair of conjugate split
primes occurs, and $1+\ii$ has exponent at most one. Thus for
any finitely supported weights,
\begin{equation}\label{eq:UF}
 \begin{aligned}
 &\sum_{\substack{w\in\Z[\ii]\\(u,v)=1}}V(w)
       \sum_{\substack{d,m\ge1\\dm=|w|^2}}A_1(d)C(m)
 =\frac14\sum_{\substack{z,w\in\Z[\ii]\\(x,y)=(u,v)=1}}
 V(\bar z w)\ind_{\bar z w\ \prim}A_1(|z|^2)C(|w|^2).
 \end{aligned}
\end{equation}
The four choices of associate for $\bar z$ each determine $w$,
which accounts for the factor $1/4$.

We apply \eqref{eq:UF} with $A_1=A-A^0$. For $\A$ we take
$V(a+\ii b^3)=\Omega(b)F(a/X^{1/2},b/X^{1/6})$ for $b>0$
and $V=0$ elsewhere. We may omit $\ind_{\bar z w\ \prim}$ with
a power saving over $X^{2/3}$. Indeed, any common divisor of the
coordinates of $\bar z w$ divides both coordinates of $|z|^2w$
and of $|w|^2z$, by multiplication by $z$ and by conjugation followed
by multiplication by $w$. By primitivity it divides $(|z|^2,|w|^2)$.
Thus any prime $p$ common to the two coordinates of $\bar z w$ exceeds
$X^{\zeta_0}$ and divides $(a,b)$. The number of such points is
\[
 \ll \sum_{\substack{X^{\zeta_0}<p\ll X^{1/6}\\p\text{ prime}}}(1+X^{1/2}/p)X^{1/6}/p
    \ll X^{2/3-\zeta_0}+X^{1/6}\log X .
\]
For each nonzero point the sum of the absolute weights over its
factorizations is at most $X^{o(1)}$ by the divisor bound in
$\Z[\ii]$. For $\Comp$ we take $V(w)=X^{-1/3}W(w/X^{1/2})$
and use the same calculation with $X^{1/2}$ in place of $X^{1/6}$
when counting second coordinates. Proposition~\ref{p:main} now
gives the required estimate for $\A$. For $\Comp$ we fix $w$ and
use \eqref{eq:SW} with $q=1$ followed by two-dimensional partial
summation. The derivatives of $W(\bar z w/X^{1/2})$ with respect
to $z/\sqrt D$ are uniformly bounded, and $X^{-1/3}DM=X^{2/3}$.

It remains to compare the two weighted sums with the weight
\begin{equation}\label{eq:sur}
 \sum_{m\mid n}C(m)
          \frac{U_D(n/m)}{\Delta_Z}\ind_{(n/m,P_Z)=1}.
\end{equation}
We convolve $U_D(Dt)$ with a smooth probability density
obtained by rescaling a fixed bump to $[-(\log X)^{-J'},(\log X)^{-J'}]$.
Denote the resulting nonnegative function by $\sur$.
Choose a nonnegative $\psi_1\in C_c^\infty(\R)$ with $\psi_1\ge1$
on $[-1,1]$. For each rescaled summand in \eqref{eq:UD} we take
its total variation measure on the interior of the interval and
add an atom at each end, with mass equal to the height of the
summand there.
If the interval consists of a single point, we count both atoms.
The sum $\nu_0$ of these measures has mass $\ll_{\zeta_0}1/\log X$
and satisfies
\[
 |U_D(Dt)-\sur(t)|\le
 \nu_0([t-(\log X)^{-J'},t+(\log X)^{-J'}])
 \le E_0(t):=\int_{\R}\psi_1((t-y)(\log X)^{J'})\dd\nu_0(y).
\]
Both smooth functions have derivatives of each fixed order bounded by
powers of $\log X$. More precisely, the mass bound for $\nu_0$ gives
\[
 \|E_0^{(r)}\|_\infty\ll_r (\log X)^{rJ'-1}\quad(r\ge0),\qquad
 \int_{\R}E_0(t)\dd t\ll (\log X)^{-J'-1}.
\]
To bound the error for either measure,
we drop the coprimality condition and use \eqref{eq:Gamma} with
divisor $m$ and weight $E_0(n/(Dm))$. This gives an error
\[
 \ll X^{2/3}(\log X)^{-J'}\Delta_Z^{-1}\sum_{\substack{m\asymp M\\\mu^2(m)=1}}\Gamma(m)
       +O(X^{2/3-c}).
\]
Indeed polar coordinates give
\[
 \iint_{\R^2} W(u+\ii v) E_0(X(u^2+v^2)/(Dm))\dd u\dd v
     \le \pi\|W\|_\infty(Dm/X)\int_{\R} E_0(t)\dd t\ll (\log X)^{-J'}
\]
since $Dm\asymp X$. Here $M\le X^{2/3-\delta}$, and the sum over
$m$ is bounded by a fixed power of $\log X$ since $\Gamma(p)\le2/p$.
Choosing $J'$ large enough gives the desired error.

In \eqref{eq:sur} we may now replace $U_D(n/m)$ by $\sur(n/(Dm))$.
The two Bonferroni truncations give terms with $mr\mid n$, where
$r\mid P_Z$ and $\omega(r)\le j_0+1$. Since $Z<X^{\zeta_0}$ and
$m$ is squarefree and rough, $mr$ is squarefree and
$mr\ll MX^{o(1)}\le X^{2/3-\delta/2}$. Each modulus has at most
$\tau(mr)$ such factorizations, so the combined smooth weights
satisfy the derivative bounds of Proposition~\ref{p:I}.
We bound the truncation error by weighting the difference of
the upper and lower sums with $|C(m)|$, using $\sur\ge0$.
By \eqref{eq:Gamma} and $\Gamma(mr)=\Gamma(m)\Gamma(r)$, the
error for either measure is
\[
 \ll X^{2/3}(\log X)^{O(1)}
 \frac{(1+\sum_{\substack{p\le Z\\p\text{ prime}}}\Gamma(p))^{j_0+1}}{(j_0+1)!}
       +O(X^{2/3-c})\ll_H X^{2/3}(\log X)^{-H}.
\]
Applying \eqref{eq:I} to the truncated sums with the original
coefficients $C(m)$ now gives \eqref{eq:window}.
\end{proof}

\subsection{A lower bound for the weighted prime sum.}\label{s:sieve}\label{ss:selberg}

\begin{prop}\label{p:weighted-primes}
Assume Proposition~\ref{p:main}. One can choose $0<\delta<1/200$
and the associated parameters $h,\omega,\nu$ so that, for all
sufficiently large $X$,
\begin{equation}\label{eq:positivity}
                  \A(\ind_{\pr})\ge \frac{X^{2/3}}{3\log X}\int_1^2 g_0(t)\dd t.
\end{equation}
The bound is uniform in the scales and prime sets satisfying
the conditions in Subsection~\ref{ss:weighted-sequences}, with
fixed constants in the lower bounds for their cardinalities.
\end{prop}

\begin{lemma}\label{l:selberg-upper}
Let $(v_n)_{n\ge1}$ be a finitely supported sequence of nonnegative
real numbers, and let $P$ be a product of distinct primes
$\le X^{1/1000}$. Suppose that, for every $e\mid P$,
\[
 \sum_{\substack{n\ge1\\e\mid n}}v_n=Y\beta(e)+R_e,
\]
where $Y>0$, $\beta$ is multiplicative with $\beta(1)=1$,
and $0<\beta(p)<1$, $\beta(p)\le2/p$ for $p\mid P$.
Then, for sufficiently large $X$,
\[
 \sum_{\substack{n\ge1\\(n,P)=1}}v_n
 \le 2Y\prod_{p\mid P}(1-\beta(p))
       +\sum_{\substack{e\mid P\\e<X^{0.06}}}3^{\omega(e)}|R_e|.
\]
\end{lemma}

\begin{proof}
We use Selberg's upper bound sieve in the form of
\cite[pp.~11--12]{HBs}.
The Selberg majorant with cutoff $Z_0=X^{0.03}$ gives the
stated remainder and the main term $Y/G$, where
\[
             G=\sum_{\substack{e\mid P\\e<Z_0}}
                         \prod_{p\mid e}\frac{\beta(p)}{1-\beta(p)} .
\]
Since Selberg's inequality holds pointwise, it applies with
nonnegative weights. To bound the main term, we select each prime
$p\mid P$ independently with probability $\beta(p)$. The product
of the selected primes is less than $Z_0$ with probability
$G\prod_{p\mid P}(1-\beta(p))$. Since $\sum_{\substack{p\le t\\p\text{ prime}}}(\log p)/p=\log t+O(1)$,
the expected logarithm of this product is at most $0.002\log X+O(1)$.
Markov's inequality therefore gives a lower bound of $1/2$ for
this probability.
\end{proof}

In the next two lemmas, $\D$ denotes either $\A$ or $\Comp$,
with the scales and prime sets fixed as in
Subsection~\ref{ss:weighted-sequences}.
For squarefree $d$ write
\[
 \D(\ind_{d\mid n})=c_W X^{2/3}\Gamma(d)+r_d,\qquad
 c_W=\frac1{\zeta(2)}\iint_{\R^2}W(u+\ii v)\dd u\dd v.
\]
\begin{lemma}\label{l:sifted-divisors}
If $d\le X^{0.53}$ is squarefree and $\mathcal P$ is any set of primes
$\le X^{1/1000}$ not dividing $d$, then
\begin{align}
 \D\biggl(\ind_{d\mid n}\prod_{p\in\mathcal P}\ind_{p\nmid n}\biggr)
 &\le 2c_W X^{2/3}\Gamma(d)\prod_{p\in\mathcal P}(1-\Gamma(p))
                +\mathcal R_d,\label{eq:sieve}\\
 \sum_{\substack{1\le d\le X^{0.53}\\\mu^2(d)=1}} C^{\omega(d)}\mathcal R_d
 &\ll_C X^{2/3-c} .\nonumber
\end{align}
Here $C\ge1$ is any fixed constant, $c>0$, and the nonnegative
errors $\mathcal R_d$ are independent of $\mathcal P$.
In particular the coefficient $2c_W$ is uniform in $\delta,h$ and
the choice of the sets of primes in \eqref{eq:omega}.
\end{lemma}

\begin{proof}
For each fixed $C\ge1$,
\[
 \sum_{\substack{1\le d\le X^{0.62}\\\mu^2(d)=1}} C^{\omega(d)}|r_d|\ll_C X^{2/3-c}.
\]
This follows from \eqref{eq:Gamma} with $G_d=1$ on choosing
coefficients of modulus $C^{\omega(d)}\le X^{o(1)}$ whose phases
cancel those of $r_d$.
If $\Gamma(d)=0$, the left side vanishes by primitivity. Otherwise
we apply Lemma~\ref{l:selberg-upper} to the restriction of $\D$ to
multiples of $d$, with $Y=c_W X^{2/3}\Gamma(d)$, $\beta=\Gamma$
and $P$ the product of the primes in $\mathcal P$ of positive
density. We may take
\[
           \mathcal R_d=\sum_{\substack{1\le e<X^{0.06}\\(e,d)=1,\ \mu^2(e)=1}}
                          3^{\omega(e)}|r_{de}|.
\]
Since $de\le X^{0.59}$ and the sum of $C^{\omega(d)}3^{\omega(e)}$
over factorizations of a squarefree integer $l=de$ is
$(C+3)^{\omega(l)}$, the bound for $r_l$ proves \eqref{eq:sieve}.
\end{proof}

We have $\Gamma(2)=1/3$, $\Gamma(p)=2/(p+1)$ at split primes and
$\Gamma(p)=0$ at inert primes. Mertens' theorem in the progression $1\bmod4$
\cite{Williams} and the bound $\Gamma(p)\le2/p$ give
\begin{equation}\label{eq:gamma-mertens}
 \sum_{\substack{p\le t\\p\text{ prime}}}\Gamma(p)=\log\log t+O(1),\qquad
 \sum_{\substack{p\le t\\p\text{ prime}}}\Gamma(p)\log p\le 2\log t+O(1)\qquad(t\ge2).
\end{equation}

Fix a real $J\in C_c^\infty(\R)$ equal to one on $[0,0.35]$
and zero on $[0.40,\infty)$. For positive integers $d,n$, write
\[
 t_d=\frac{\log d}{\log X},\qquad
 H(n)=\sum_{d\mid n}\mu(d)J(t_d).
\]

\begin{lemma}\label{l:sieve-exceptions}
Fix $0<\zeta_0<1/1000$. The following estimates hold for
$\D=\A$ and for $\D=\Comp$.
\begin{enumerate}
\item[\textup{(i)}] The contribution from integers with a small prime factor satisfies
\begin{equation}\label{eq:smallp}
 \D\left(|H|\ind_{P^-(n)\le X^{\zeta_0}}\right)
             \ll_{J,W}\zeta_0 X^{2/3}/\log X+o(X^{2/3}/\log X).
\end{equation}

\item[\textup{(ii)}] The rough integers satisfy
\[
 \begin{aligned}
 \D\big(\ind_{P^-(n)>X^{\zeta_0}}\big)
       &\ll_{\zeta_0,W}\frac{X^{2/3}}{\log X},\\
 \D\big(\ind_{P^-(n)>X^{\zeta_0}}\ind_{\mu^2(n)=0}\big)
       &=o(X^{2/3}/\log X).
 \end{aligned}
\]

\item[\textup{(iii)}] For an interval $\mathcal I\subset[0.25,0.53]$, define
\[
 \mathcal N_{\mathcal I}(n)=
 \sum_{\substack{d\mid n\\\mu^2(d)=1,\ t_d\in\mathcal I}}1.
\]
 Then
\begin{equation}\label{eq:strip}
 \D(\ind_{\rm rough}\mathcal N_{\mathcal I})
       \ll_{\zeta_0,W}|\mathcal I|\,X^{2/3}/\log X+o(X^{2/3}/\log X).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Write $J(t)=\int_\R\widehat J(\xi)\ee(\xi t)\dd\xi$
and let $H_0=2+2\pi|\xi|$. At frequency $\xi$ the sum over divisors
has absolute value
\[
 \biggl|\prod_{p\mid n}(1-\ee(\xi t_p))\biggr|
        \le\prod_{p\mid n}\min(2,H_0t_p).
\]
Set $Y=X^{1/(1000H_0)}$ and let $k$ be the number of distinct
prime factors of $n$ that are at least $Y$. Then
\[
 2^k\le 2^{32}\!
       \sum_{\substack{d\mid n,\ d\ {\rm squarefree}\\
                  d\le X^{0.04},\ P^-(d)\ge Y}}
                         (2^{64})^{\omega(d)} .
\]
For $k<32$ the term $d=1$ suffices. Otherwise the product of the
smallest $\lfloor k/32\rfloor$ of these primes is at most
$(2X)^{1/32}$, and $64\lfloor k/32\rfloor\ge k$.

We include each prime $p<Y$ in the sieve independently with
probability $1-H_0 t_p$. An integer survives the sieve with
probability $\prod_{p\mid n,\ p<Y} H_0t_p$. On taking expectations
in \eqref{eq:sieve}, the product in the main term becomes
\[
 \prod_{p<Y}(1-\Gamma(p)+H_0t_p\Gamma(p))
       \ll \prod_{p<Y}(1-\Gamma(p))\ll H_0/\log X .
\]
For $Y\ge2$ the first inequality follows from
$H_0\sum_{\substack{p<Y\\p\text{ prime}}}t_p\Gamma(p)\ll1$. For $Y<2$ the product is one
and $H_0/\log X$ has a positive absolute lower bound.
The sum of the main weights for $d$ is at most
\[
 \prod_{Y\le p\le2X}\big(1+2^{64}\Gamma(p)\big)
             \ll H_0^{C_1}
\]
for an absolute constant $C_1$, by \eqref{eq:gamma-mertens}.

Suppose first that $X^{\zeta_0}<Y$. We distinguish a prime
$p\le X^{\zeta_0}$ dividing $n$ and sum over all possible choices
for an upper bound. We apply \eqref{eq:sieve} to $pd$, omitting
$p$ from the sieve but retaining the factor $H_0t_p$.
This changes the product by at most a bounded factor. The sum
over the distinguished prime thus introduces a factor
$\ll H_0\sum_{\substack{p\le X^{\zeta_0}\\p\text{ prime}}}t_p\Gamma(p)\ll H_0\zeta_0$
for large $X$. If $X^{\zeta_0}\ge Y$, we simply drop the condition
on the least prime factor and multiply the main bound by
$1000H_0\zeta_0\ge1$.

In the first case $p\nmid d$, $H_0t_p\le10^{-3}$ and
$pd\le X^{0.041}$. For each $pd$ the number of choices of the
distinguished prime is $\le\omega(pd)$, which we can absorb by
enlarging the fixed exponential weight in \eqref{eq:sieve}.
In either case the total remainder is $O(X^{2/3-c})$ uniformly
in $\xi$. Integrating the main bound
$O_W(H_0^{C_1+2}\zeta_0 X^{2/3}/\log X)$ and the error over $\xi\in\R$
against $|\widehat J(\xi)|\dd\xi$ proves \eqref{eq:smallp}, since
all the polynomial moments of this measure are finite.

\textup{(ii)} The first bound follows from \eqref{eq:sieve} with $d=1$.

The rough integers divisible by a prime square have mass
$o(X^{2/3}/\log X)$. For $\A$, if $X^{\zeta_0}<p\le X^{0.39}$
and $p^2\mid a^2+b^6$, then $p\nmid b$, so $a$ lies in at most
two residue classes modulo $p^2$. This range contributes
$\ll (\log X)^{h+1}X^{1/6}(X^{1/2-\zeta_0}+X^{0.39})=o(X^{2/3}/\log X)$.
If $p>X^{0.39}$, there are only $O(X^{1-0.39})$ possible integers
in all, each with at most $X^{o(1)}$ representations as a sum of
two squares. In the case of $\Comp$ this last argument applies to
the entire range $p>X^{\zeta_0}$ because of the factor $X^{-1/3}$.

\textup{(iii)} We apply \eqref{eq:sieve} to each rough $d$, taking all primes
$\le X^{\zeta_0}$ in the sieve. To bound the sum of $\Gamma(d)$,
we distinguish a prime $p\mid d$ and fix $d'=d/p$.
For $[u,v]\subset[\zeta_0,1]$, Mertens' estimate gives
\[
 \sum_{\substack{p\text{ prime}\\u\le t_p\le v}}\Gamma(p)
 \le\frac{2}{\zeta_0 \log X}\sum_{\substack{X^u\le p\le X^v\\p\text{ prime}}}\frac{\log p}{p}
 \le\frac{2(v-u)}{\zeta_0}+O_{\zeta_0}(1/\log X).
\]
We use this bound for the closure of
$(\mathcal I-t_{d'})\cap[\zeta_0,1]$ whenever this set is nonempty.
The sum over $d'$ is bounded by
$\prod_{X^{\zeta_0}<p\le2X}(1+\Gamma(p))\ll_{\zeta_0}1$,
which proves \eqref{eq:strip} uniformly for all such intervals.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:weighted-primes}]
Fix the scales and prime sets.
We have $\Err(H)=O(X^{2/3-c})$
by \eqref{eq:I}. For $X<n<2X$ we have $H(n)=1$ if $n$ is prime.
If $n$ is composite and $p\mid n$ with $p>X^{2/3}$, then all
terms with $p\mid d$ vanish, whereas every divisor of $n/p$
satisfies $J(t_d)=1$. Since $1<n/p<2X^{1/3}$, the M\"obius sum
over these divisors is zero. Separating the primes in $\Err(H)$
gives $\Err(\ind_{\pr})=\Err(H)-\Err(H\ind_{\rm composite})$.
It follows from \eqref{eq:ref} that
\begin{equation}\label{eq:sievemain}
 \A(\ind_{\pr})=\left(\int_1^2 g_0(t)\dd t+o(1)\right)\frac{X^{2/3}}{\log X}-\Err(H\ind_{\rm composite}).
\end{equation}

We first discard integers with a prime factor at most
$X^{\zeta_0}$, at the cost given by \eqref{eq:smallp}.
On rough integers, $|H(n)|\ll_{J,\zeta_0}1$ since there are at most
$2/\zeta_0$ prime factors counted with multiplicity.
Lemma~\ref{l:sieve-exceptions}\textup{(ii)} therefore allows us to discard nonsquarefree integers
with an error $o(X^{2/3}/\log X)$. It remains to compare
$H$ on squarefree rough composites.

Every rough composite $n$ with $H(n)\ne0$ has a divisor $d$ with
$1/3\le t_d\le1/2+O(1/\log X)$. Indeed, all its prime factors
satisfy $t_p\le2/3$. If one satisfies $t_p\ge1/3$, we take that
prime. Otherwise we multiply successive prime factors until the sum
of their exponents first reaches $1/3$, at which point it is still
less than $2/3$. In either case, since $n>X$, the smaller of the
resulting divisor and its complement has the desired property.

We partition $(\zeta_0,2]$ into disjoint intervals of length at
most $\eta$, where $2\eta/\zeta_0<\delta$, and group the squarefree
rough composites according to their vectors $(k_j)$ of prime
factor counts. Whenever possible we choose
$0\le l_j\le k_j$ so that every sum formed by taking $l_j$ exponents
from interval $j$ for each $j$ lies in
\[
               [1/3+2\delta,\,1/2-2\delta].
\]
In a group for which no such choice is possible, each integer with
$H(n)\ne0$ has a divisor as above whose exponent lies within
$5\delta$ of $1/3$ or $1/2$. Otherwise the counts for that divisor
would give an admissible vector $(l_j)$, since the total change
in the exponent is at most $2\eta/\zeta_0$. Both intervals lie in
$[0.25,0.53]$. Applying \eqref{eq:strip} once to each interval,
we can therefore discard all these groups with a total error of
$O_{\zeta_0,J,W}(\delta X^{2/3}/\log X)+o(X^{2/3}/\log X)$.

In each remaining group we replace the $t_p$ in the subset expansion
of $H$ by the midpoints of their intervals. The resulting approximation
to $H$ is constant on the group. The pointwise error is
$\ll_{\zeta_0,J}\eta$ by the bound on $J'$, and the total error is
$O_{\zeta_0,J,W}(\eta X^{2/3}/\log X)$. On squarefree integers
the indicator of the group equals
\[
 \biggl(\prod_j\binom{k_j}{l_j}\biggr)^{-1}
       \sum_{\substack{d,m\ge1\\dm=n}}A_{\boldsymbol l}(d) C_{\boldsymbol k-\boldsymbol l}(m),
\]
where the two indicators prescribe the respective counts among
squarefree rough integers. In interval $j$ there are
$\binom{k_j}{l_j}$ ways to choose the primes dividing $d$, and
the remaining primes determine $m$. Extending the convolution to
nonsquarefree integers adds only rough integers, each with at most
$2^{2/\zeta_0}$ factorizations. For a fixed partition their total
contribution is $o(X^{2/3}/\log X)$. We divide the range of $d$
into $O(\log X)$ dyadic intervals $[D,2D)$. On each contributing
interval \eqref{eq:Drange} holds for large $X$, since
$|t_d-\log D/\log X|\le(\log2)/\log X$. We may restrict $m$ to
$M/2<m<2M$. By Proposition~\ref{p:window} with logarithmic exponent
$H'>2$, the $O(\log X)$ intervals contribute
$O(X^{2/3}(\log X)^{1-H'})=o(X^{2/3}/\log X)$ per group. The number
of groups is independent of $X$.

It follows that
\begin{equation}\label{eq:totcost}
 |\Err(H\ind_{\rm composite})|
 \le \big(C_{J,W}\zeta_0+C_{\zeta_0,J,W}(\delta+\eta)+o(1)\big)X^{2/3}/\log X .
\end{equation}
With $J$ and $W$ fixed, we choose $\zeta_0$ so that the first
term in parentheses in \eqref{eq:totcost} is less than
$\frac14\int_1^2 g_0(t)\dd t$. We then choose $\delta$ and $\eta$
so that the second term satisfies the same bound and
$2\eta/\zeta_0<\delta$. Once $\delta$ is fixed, we choose
$h,\omega,\nu$ as in Proposition~\ref{p:main}. The coefficients of
$\zeta_0$ and $\delta+\eta$ in \eqref{eq:totcost} are independent
of these parameters.
Combining \eqref{eq:sievemain} and \eqref{eq:totcost} now gives
\eqref{eq:positivity} for all sufficiently large $X$.
\end{proof}

\section{Reduction of the bilinear sum}\label{s:BA}

We begin the proof of Proposition~\ref{p:main}.
Proposition~\ref{p:bilinear-reduction} reduces the required bilinear
estimate to bounds for three weighted sums, distinguished by the
conductors of a character and its cube; an arbitrary logarithmic
saving for each sum suffices.

Let $\mathcal S$ denote the sum in \eqref{eq:BA}. After Cauchy's
inequality, the two equations $[z_j,w]=b_j^3$ $(j=1,2)$ give
\[
 [z_1,z_2]w=b_1^3z_2-b_2^3z_1.
\]
Thus the longer variable $w$ can be eliminated when $[z_1,z_2]\ne0$.
Writing $b_j=gt_j$ removes the common cube $g^3$ from the determinant,
and integrality of $w$ becomes a cubic congruence.

\subsection{The sampled divisor.}\label{ss:sampling}
Let $\lambda=\delta/100$. The reductions in this section hold for
every fixed choice of exponents satisfying
\[
 0<\gamma_0<\delta/400,\qquad 0<\omega<\gamma_0/10.
\]
There is an integer $h\ge1$ such that
$0.14\delta\le1/6-\lambda-h\omega\le0.15\delta$
since $\omega<0.01\delta$. For this choice we require
$0<\nu<\min(\omega/10,\delta/(1000(h+1)))$.
The exponent defining $S$ varies by at most $(h+1)\nu$, so the
first line of \eqref{eq:scales} implies the second.

For fixed scales and $D=X^\alpha$ as in \eqref{eq:Drange}, choose
$0\le m\le h$ such that
\begin{equation}\label{eq:G}
    G=K\prod_{i=1}^mP_i=X^{\alpha-1/3-\gamma},
                    \qquad\gamma_0\le\gamma\le2\gamma_0 .
\end{equation}
The exponent of the first partial product is at most $\lambda+\nu$
and that of the last is at least $1/6-0.15\delta$.
Since $\alpha-1/3\in[\delta,1/6-\delta]$ and the increments are
at most $\omega+\nu<\gamma_0$, one of the partial products has
the required exponent.
This choice depends only on $D$ and the scales. Write
\begin{equation}\label{eq:split}
 \begin{gathered}
 c=\prod_{i=1}^m p_i,\qquad g=c\ell,\qquad r=\prod_{i=m+1}^h p_i,\qquad s=gr,\\
 C_0=G/K,\qquad U=X^{1/6}/G,\qquad A=D/G^3 .
 \end{gathered}
\end{equation}
The variables $c,\ell,r$ are independent, with $c\asymp C_0$ and
$g\asymp G$. In the sums below, the products $c,g,r$ are determined
by the displayed tuples of primes as in \eqref{eq:split}.
The normalizing factors count all tuples, irrespective of any
restrictions in the summand. An empty product is one, and a sum
over an empty tuple has one term. We have
\begin{equation}\label{eq:BA4}
 U=X^{1/2-\alpha+\gamma},\qquad
 A=X^{1-2\alpha+3\gamma}=U^2 X^\gamma,\qquad N=AK^3=D/C_0^3 .
\end{equation}
In particular $U\ge X^\delta$ and $A\ge X^{2\delta}$.
The relation $GX^{1/3}/D=X^{-\gamma}$ supplies the diagonal saving
after Cauchy's inequality.
For a positive integer $t$, let
\[
 \vartheta(t)=\frac1{\prod_{i=m+1}^h\#\mathcal P_i}
       \sum_{\substack{p_i\in\mathcal P_i\ (m<i\le h)\\
                       r=\prod_{i=m+1}^h p_i}}
                r\ind_{r\mid t}.
\]
Then $\vartheta(t)\ll (\log X)^{h}$ for $t\asymp U$ by the argument for
\eqref{eq:omega}. For every test function $P$,
\[
 \sum_{b\ge1}\Omega(b)P(b)
 =\frac1{\#\mathcal L_K\prod_{i=1}^m\#\mathcal P_i}
  \sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le m)\\
                  g=\ell\prod_{i=1}^m p_i}}
       g\sum_{t\ge1}\vartheta(t)P(gt).
\]
Indeed, when $b=gt$ we have $gr\mid b\iff r\mid t$ regardless
of $(t,g)$. In particular, the weight on $b$ is independent of $D$.

\subsection{Elimination of the longer variable.}\label{ss:cauchy-reduction}

For $q\ge1$ let $U_q=(\Z/q\Z)^\times$, with $U_1$ the trivial group.
If $z,w$ are primitive and $q\mid[z,w]$, let $\rho_q(z,w)\in U_q$
be the unique element such that $z\equiv\rho_q(z,w)w\bmod q$.
Modulo each prime power dividing $q$, a unit coordinate of $w$
determines the scalar, which is a unit by the primitivity of $z$.

For primitive $z_1,z_2$ with $[z_1,z_2]=g^3n\ne0$ and
positive integers $t_1,t_2$, define
\begin{align*}
 \widetilde z_i&=z_i/\sqrt D,\qquad s_i=gt_i/X^{1/6},\qquad v_0=[\widetilde z_1,\widetilde z_2],\\
 \widetilde w&=(s_1^3 \widetilde z_2-s_2^3 \widetilde z_1)/v_0,\\
 \Phi(\widetilde z_1,\widetilde z_2;s_1,s_2)
   &=F(\Re(\overline{\widetilde z_1}\widetilde w),s_1)F(\Re(\overline{\widetilde z_2}\widetilde w),s_2).
\end{align*}
Let $A_g=D/g^3$ and $U_g=X^{1/6}/g$. Define the normalized sum
\begin{equation}\label{eq:BA7}
 \begin{aligned}
 \mathcal B={}&\frac1{D^2\#\mathcal L_K\prod_{i=1}^m\#\mathcal P_i}
 \sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le m)\\
                 g=\ell\prod_{i=1}^m p_i}} g^3\\
 &\quad\cdot\sum_{\substack{z_1,z_2\in\Z[\ii],\ n\in\Z\setminus\{0\}\\
            (x_j,y_j)=1\ (j=1,2)\\{[z_1,z_2]}=g^3n}}
       a_{z_1}\bar a_{z_2}\frac{A_g}{U_g^2}
       \sum_{t_1,t_2\ge1} \vartheta(t_1)\vartheta(t_2)\Phi(\widetilde z_1,\widetilde z_2;s_1,s_2)\,
       \ind_{t_1^3\equiv\rho_{|n|}(z_1,z_2)t_2^3\bmod |n|}.
 \end{aligned}
\end{equation}

\begin{lemma}\label{l:cauchy-reduction}
With the sampling parameters of Subsection~\ref{ss:sampling},
\begin{equation}\label{eq:cauchy-reduction}
 \frac{|\mathcal S|^2}{X^{4/3}}
 \ll \biggl(\frac1M\sum_{w\in\Z[\ii]}|b_w|^2\biggr)
          \left(X^{-\gamma+o(1)}+|\mathcal B|\right).
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
  C_g(z,w)=a_z\sum_{t\ge1}\vartheta(t)F(\Re(\bar z w)/X^{1/2},gt/X^{1/6})
                       \ind_{[z,w]=g^3t^3}.
\]
Then
\[
 \mathcal S=\frac1{\#\mathcal L_K\prod_{i=1}^m\#\mathcal P_i}
 \sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le m)\\
                 g=\ell\prod_{i=1}^m p_i}}
 g\sum_{\substack{w\in\Z[\ii]\\(u,v)=1}}b_w
       \sum_{z\in\Z[\ii]} C_g(z,w).
\]
We apply Cauchy's inequality with the uniform probability measure on
$g$ and counting measure on $w$. In the resulting bound
for $|\mathcal S|^2$, the first factor satisfies
$\sum_{w\in\Z[\ii]}|b_w|^2\ll M(\log X)^{O(1)}$, and the second is
\begin{equation}\label{eq:CS1}
 \begin{aligned}
 &\frac1{\#\mathcal L_K\prod_{i=1}^m\#\mathcal P_i}
 \sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le m)\\
                 g=\ell\prod_{i=1}^m p_i}} g^2\\
 &\quad\cdot\sum_{\substack{w\in\Z[\ii]\\(u,v)=1}}
 \biggl|\sum_{z\in\Z[\ii]} a_z\sum_{t\ge1}\vartheta(t)
 F(\Re(\bar z w)/X^{1/2},gt/X^{1/6})
                          \ind_{[z,w]=g^3t^3}\biggr|^2 .
 \end{aligned}
\end{equation}
A vector class modulo $q$ is primitive if no prime divisor of $q$
divides both coordinates. Let $\proj_q$ denote the set of orbits
of primitive classes under $U_q$, with $\proj_1$ a singleton.
Write $[z]_q$ for the class of a primitive vector. For $\mathfrak u\in\proj_q$
the inverse image of all scalar multiples of a representative,
including nonunit multiples, is a lattice $\Lambda_{\mathfrak u}$ of index $q$.

For primitive $w$, only those $z$ with $[z]_{g^3}=[w]_{g^3}$ contribute.
Consequently, for every $g$,
\[
 \begin{aligned}
 \sum_{\substack{w\in\Z[\ii]\\(u,v)=1}}
       \biggl|\sum_{z\in\Z[\ii]} C_g(z,w)\biggr|^2
 &=\sum_{\mathfrak u\in\proj_{g^3}}
   \sum_{\substack{w\in\Z[\ii],\ [w]_{g^3}=\mathfrak u\\(u,v)=1}}
       \biggl|\sum_{\substack{z\in\Z[\ii],\ [z]_{g^3}=\mathfrak u\\(x,y)=1}}
                    C_g(z,w)\biggr|^2\\
 &\le\sum_{\mathfrak u\in\proj_{g^3}}\sum_{w\in\Lambda_{\mathfrak u}}
       \biggl|\sum_{\substack{z\in\Z[\ii],\ [z]_{g^3}=\mathfrak u\\(x,y)=1}}
                    C_g(z,w)\biggr|^2 .
 \end{aligned}
\]
A nonprimitive $w$ may lie in several lattices, but the additional
terms are all nonnegative.
The support of $F$ and the identity
$\Re(\bar z w)^2+[z,w]^2=|z|^2|w|^2$ imply $|w|\asymp\sqrt M$.

In the expanded sum, $[z_1,z_2]=0$ implies $z_2=z_1$ and $t_2=t_1$
by primitivity and positivity of the two determinants.
For fixed $z,t$, consecutive lattice points on the line of possible
$w$ are a distance $|z|$ apart. Hence there are
$O(1+\sqrt{M/D})=O(X^{1/2}/D)$ such points in the range of summation.
After division by $DX^{1/3}$ the diagonal contribution is
\begin{equation}\label{eq:BA5}
 \ll (\log X)^{O(1)}\frac{G^2DU(X^{1/2}/D)}{DX^{1/3}}
    =(\log X)^{O(1)}\frac{GX^{1/3}}{D}\ll X^{-\gamma+o(1)} .
\end{equation}

Off the diagonal, $\Delta=[z_1,z_2]=g^3n\ne0$.
Solving the two determinant equations gives a unique $w$, which
is integral precisely when the following congruence holds.
\begin{equation}\label{eq:BA6}
   w=\frac{t_1^3 z_2-t_2^3 z_1}{n},\qquad
   t_1^3\equiv \rho_{|n|}(z_1,z_2)t_2^3\bmod |n|.
\end{equation}
Indeed, modulo $|n|$ the numerator is
$(t_1^3-\rho_{|n|}(z_1,z_2)t_2^3)z_2$. Since $z_2$ is primitive,
a scalar annihilates it only if the scalar vanishes modulo $|n|$.
Conversely the congruence gives an integral $w$ in the required
lattice, since $g^3\mid[z_1,w]$. The pair $z_1,z_2$ determines the
class $\mathfrak u$, so this solution is counted once. 
Since $DM=X$, the definitions above give $\widetilde w=w/\sqrt M$.
As $F$ is real, the off-diagonal contribution to the enlarged sum
of squares, divided by $DX^{1/3}$, is precisely $\mathcal B$.
Here
$g^3 A_g/(D^2 U_g^2)=g^2/(DX^{1/3})$.
The two points share the same $g$, whereas the two sums in
$\vartheta(t_1)\vartheta(t_2)$ are over independent choices of $r$. The factor
$A_g/U_g^2=D/(gX^{1/3})\asymp X^\gamma$ is the reciprocal of the
diagonal factor $gX^{1/3}/D$.

Combining \eqref{eq:CS1}, \eqref{eq:BA5} and \eqref{eq:BA7},
and using $DM=X$, gives \eqref{eq:cauchy-reduction}.
\end{proof}

\subsection{Reduction by conductor.}\label{ss:conductor-reduction}

In $\mathcal B$, restrict $h_1=(t_1,t_2)$ to $h_1\le(\log X)^{J_1}$
and insert a smooth cutoff $0\le\Xi(v_0)\le1$ which vanishes for
$|v_0|\le(\log X)^{-J_2}$ and equals one for
$|v_0|\ge2(\log X)^{-J_2}$. Here
$\Xi(v_0)=\Xi_0((\log X)^{J_2}v_0)$ with $\Xi_0$ fixed;
$J_1,J_2$ are positive constants. The sampled divisor $g$ is
common to $b_1,b_2$, so $(b_1,b_2)=gh_1$.

Write
\[
 \frac{A_g}{U_g^2}\Xi(v_0)\Phi
   =\frac{|n|}{U^2}\left(\frac{U}{U_g}\right)^2
                        \frac{\Xi(v_0)}{|v_0|}\Phi .
\]
We restrict the sum to $A (\log X)^{-J_2}/C_1\le|n|\le C_1 A$.
For $C_1$ sufficiently large and fixed, this range contains the
support and is independent of $c,\ell$. Apart from the factor
$|n|/U^2$, we expand the real weight in a Fourier series in the
variables
\[
             \widetilde z_1,\ \widetilde z_2,\ c/C_0,\ \ell/K,\ t_1/U,\ t_2/U .
\]
Here $g/G=(c/C_0)(\ell/K)$, $U/U_g=g/G$, and
$s_i=(g/G)(t_i/U)$. On the product of the two fixed annuli,
the two fixed intervals for the scales and two fixed enlarged
intervals for $t_i/U$, we have
\begin{align*}
 \left(\frac{U}{U_g}\right)^2\frac{\Xi(v_0)}{|v_0|}\Phi
    &=\sum_{\nu'\in\Z^8}\lambda_{\nu'}
       L_{1,\nu'}(\widetilde z_1)L_{2,\nu'}(\widetilde z_2)
       C_{\nu'}(c/C_0)D_{\nu'}(\ell/K)
       V_{1,\nu'}(t_1/U)V_{2,\nu'}(t_2/U),\\
 \sum_{\nu'\in\Z^8}|\lambda_{\nu'}|&\ll (\log X)^{O(1)} .
\end{align*}
The factors multiplying each Fourier coefficient have modulus at most one,
and the coefficients are independent of $n$ and of the sampled primes.

Write $\cond(\chi)$ for the primitive conductor of a Dirichlet
character. Functions on $U_v$, including characters, are extended
by zero at nonunits. An expression containing an inverse has value
zero if the denominator is a nonunit in the indicated modulus.
We normalize the Fourier coefficients by
$\widehat F(\chi)=\frac1{\varphi(v)}\sum_{x\in U_v}F(x)\overline{\chi(x)}$.

For each term in the expansion we define a function on $U_{|n|}$ by
\begin{equation}\label{eq:BA9}
 f_n(x)=\frac{|n|}{U^2}
    \sum_{\substack{t_1,t_2\ge1\\(t_1,t_2)\le (\log X)^{J_1}}}
     \vartheta_1(t_1)\vartheta_2(t_2)\ind_{t_1^3\equiv x t_2^3\bmod |n|},
\end{equation}
where $\vartheta_i(t)=\vartheta(t)V_{i,\nu'}(t/U)$ on the fixed enlarged intervals
and $\vartheta_i(t)=0$ outside them. We take $f_n=0$ outside the common range for $n$. Suppressing
$\nu'$ in the notation for the weights, we write
$a_1(z)=a_z L_{1,\nu'}(z/\sqrt D)$ and
$a_2(z)=\bar a_z L_{2,\nu'}(z/\sqrt D)$. For a family $f=(f_n)$,
the contribution of this term, apart from the coefficient
$\lambda_{\nu'}$, is
\[
 \begin{aligned}
 \mathcal B_{\nu'}(f)
 &=\frac1{D^2\#\mathcal L_K\prod_{i=1}^m\#\mathcal P_i}
 \sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le m)\\
                 c=\prod_{i=1}^m p_i}}
   c^3\ell^3 C_{\nu'}(c/C_0)D_{\nu'}(\ell/K)\\
 &\quad\cdot\sum_{\substack{z_1,z_2\in\Z[\ii],\ n\in\Z\setminus\{0\}\\
            (x_j,y_j)=1\ (j=1,2)\\{[z_1,z_2]}=c^3\ell^3n}}
     a_1(z_1)a_2(z_2)f_n(\rho_{|n|}(z_1,z_2)).
 \end{aligned}
\]
In particular, $\vartheta_i$ is independent of $n,c,\ell$. A common range
for $n$ is needed because the cutoff $\Xi(v_0)$ depends on $g$
through $v_0=n/A_g$.

Fourier inversion of the cubic congruence involves both a
character $\psi$ and its cube $\psi^3$.
Let $\kappa_0=\delta/1000$ and let $\kappa>0$ be fixed.
We decompose $f_n=\sum_{i=0}^2 f_n^{(i)}$, where $f_n^{(i)}$ is the
projection onto the characters in row $i$ of the following table.
\begin{equation}\label{eq:BA12}
 \begin{array}{ll}
 0 & \cond(\psi)\le X^{\kappa_0},\\
 1 & \cond(\psi)> X^{\kappa_0},\quad \cond(\psi^3)> X^\kappa,\\
 2 & \cond(\psi)> X^{\kappa_0},\quad \cond(\psi^3)\le X^\kappa .
 \end{array}
\end{equation}

\begin{prop}\label{p:bilinear-reduction}
For every fixed $L>0$, the constants $J_1,J_2$ can be chosen so that
\begin{equation}\label{eq:bilinear-reduction}
 \frac{|\mathcal S|^2}{X^{4/3}}
 \ll_L \biggl(\frac1M\sum_{w\in\Z[\ii]}|b_w|^2\biggr)
       \Biggl((\log X)^{-L}
       +\sum_{i=0}^2\biggl|\sum_{\nu'\in\Z^8}
              \lambda_{\nu'}\mathcal B_{\nu'}(f^{(i)})\biggr|\Biggr).
\end{equation}
In each term, $f^{(i)}$ is the projection of the family corresponding
to $\nu'$. The sums over $\nu'$ converge absolutely. Uniformly in
$n,\nu'$ and $i$, the projected kernels satisfy
\[
 \|f_n^{(i)}\|_\infty\le X^{\gamma+o(1)},\qquad
 \max_{\psi\bmod |n|}|\widehat f_n^{(i)}(\psi)|\le X^{o(1)}.
\]
They are independent of $c,\ell$ and vanish outside
$A(\log X)^{-J_2}/C_1\le|n|\le C_1A$.
\end{prop}

\begin{proof}
We first bound the errors from the two restrictions on $\mathcal B$.
Let $d=(h_1^3,n)$ and $q=|n|/d$. On cancelling the common factor
in \eqref{eq:BA6}, we see that both $t_i/h_1$ must be units modulo $q$ since
they are coprime to each other. The cube of their ratio determines
$z_1$ relative to $z_2$ modulo $q$. For fixed $g,n,t_1,t_2$ the two
rows $(a,b')$ of the matrix with columns $z_1,z_2$ therefore belong
to the same lattice of determinant $q$. By \eqref{eq:BA6} each lies
in the parallelogram
\[
 |a|\ll\sqrt D,\qquad
 |b'-(t_2/t_1)^3 a|\ll |n|\sqrt M/U^3 .
\]
This parallelogram has area $O(|n|G^3)$. We map it linearly to a
fixed box and apply the argument of \eqref{eq:ratio}. Since the
rows are independent, their coordinates in a reduced basis lie in
a rectangle of side lengths $Y_1,Y_2\gg1$ with
$Y_1Y_2\ll |n|G^3/q=G^3d$. In lattice coordinates the determinant
of the two rows has absolute value $|g^3n|/q=g^3d$.

The number of pairs of integral rows in $[-Y_1,Y_1]\times[-Y_2,Y_2]$
with prescribed nonzero determinant $m_0$ is
$\ll Y_1Y_2\log(2Y_1Y_2)\tau(|m_0|)$, where we increase each $Y_i$
to at least one if necessary. To see this, write the first row as
$k(a_0,b_0)$ with $(a_0,b_0)=1$ and $k\mid m_0$,
$k>0$. The second lies on a line with step $(a_0,b_0)$, giving
$O(1+1/s)$ choices for $s=\max(|a_0|/Y_1,|b_0|/Y_2)$.
For $a_0 b_0\ne0$ there are $O(s^2Y_1Y_2)$ possible directions of
height at most $s$. We sum over dyadic intervals with $s\le1$.
The four unit vectors on the axes contribute $O(Y_1+Y_2)$
for each $k$.

Since $\tau(g^3)\le4^{h+1}$, the number of pairs for the fixed data
is $O_h(G^3d \log X\,\tau(h_1^3))$. Also
\[
 \sum_{\substack{n\in\Z\\0<|n|\le Z_0}}(n,h_1^3)\ll Z_0\tau(h_1^3),\qquad
 \#\{t_i\asymp U:(t_1,t_2)=h_1\}\ll U^2/h_1^2.
\]
The first bound follows by summing over divisors of $h_1^3$.
For fixed $g,h_1$ the range $0<|n|\le Z_0$ thus contributes at most
\[
 \frac{G^2 (\log X)^{O(1)}}{DX^{1/3}}\frac{U^2}{h_1^2}
                 G^3 \tau(h_1^3)^2 Z_0
 = (\log X)^{O(1)}\frac{Z_0}{A}\frac{\tau(h_1^3)^2}{h_1^2}
\]
in absolute value, since $G^5AU^2=DX^{1/3}$.
For large common divisors we take $Z_0\asymp A$. For small
determinants we may take $Z_0\asymp A(\log X)^{-J_2}$, since
$v_0=n/A_g$. The total error in \eqref{eq:BA7} is therefore at most
\[
 (\log X)^{O(1)}\biggl((\log X)^{-J_2}+
       \sum_{h_1>(\log X)^{J_1}}\frac{\tau(h_1^3)^2}{h_1^2}\biggr).
\]
Since the exponent of $\log X$ outside the parentheses is fixed
before we choose $J_1,J_2$, the bound $\tau(h_1^3)^2\ll h_1^{1/2}$
suffices.

The truncated sum is
$\sum_{\nu'\in\Z^8}\lambda_{\nu'}\mathcal B_{\nu'}(f)$.
For this expansion we multiply by smooth cutoffs
supported in a larger fixed box and extend periodically, taking
the weight to be zero near $v_0=0$. Each derivative of fixed order
is bounded by a power of $\log X$, since $|v_0|\ge (\log X)^{-J_2}$
on the support. Two integrations by parts in each variable of
nonzero frequency give the stated bound for the sum of the absolute
values of the coefficients.

To estimate \eqref{eq:BA9}, fix $h_1=(t_1,t_2)$ and let
$d=(h_1^3,n)$, $q=|n|/d$. There are at most $3^{\omega(q)+1}$
unit cube roots of $x$ modulo $q$. For each root,
\eqref{eq:ratio} bounds the number of possible reduced pairs by
$O(1+U^2/(h_1^2q))$. Conversely, each admissible pair determines
one class of $x$ modulo $q$, of measure $1/\varphi(q)$ in $U_{|n|}$.
Indeed, the reduction map onto $U_q$ is surjective by lifting
at prime powers and applying the Chinese remainder theorem,
even when $(d,q)>1$. Thus for each $h_1$ the contribution to the
supremum norm is at most $X^{o(1)}(|n|/U^2+d/h_1^2)$ and that to
any Fourier coefficient is at most $X^{o(1)}d/h_1^2$ in absolute
value. Since $d\le h_1^3$ and $h_1\le (\log X)^{J_1}$, summing
these bounds and using \eqref{eq:BA4} gives
\begin{equation}\label{eq:BA10}
       \|f_n\|_\infty\le X^{\gamma+o(1)},\qquad
       \max_{\psi\bmod |n|}|\widehat f_n(\psi)|\le X^{o(1)} .
\end{equation}
More precisely, the contribution of $h_1$ to $\widehat f_n(\psi)$
vanishes unless $\cond(\psi)\mid q$, as we see by averaging over
the kernel of $U_{|n|}\to U_q$. When this divisibility holds,
we use the same letter for the character on the quotient and extend
it by zero on nonunits modulo $q$, even when it is imprimitive.
Writing $m_i=t_i/h_1$, we obtain the contribution
\begin{equation}\label{eq:BA11}
 \frac{|n|}{U^2\varphi(q)}
 \sum_{\substack{m_1,m_2\ge1\\(m_1,m_2)=1}}
        \vartheta_1(h_1m_1)\vartheta_2(h_1m_2)\bar\psi^3(m_1)\psi^3(m_2).
\end{equation}

For $e,f\mid |n|$ the simultaneous conditions
$\cond(\psi)\mid e$, $\cond(\psi^3)\mid f$ define a subgroup of the
dual group. Denote its Fourier projection by $P_{e,f}$.
Since this projection averages translates over the annihilator
of the subgroup, $\|P_{e,f}\|_{\infty\to\infty}\le1$. By M\"obius
inversion the projection onto the characters with
$\cond(\psi)=r,\ \cond(\psi^3)=s$ is
\[
             \sum_{e\mid r,\ f\mid s}\mu(r/e)\mu(s/f)P_{e,f}.
\]
Summing over the divisors $r,s$ in any of the three ranges
introduces a factor of at most $\tau(|n|)^4$. The projected functions
remain independent of $\ell$.

Each projection retains a subset of the Fourier coefficients,
so the second bound in \eqref{eq:BA10} also holds for $f_n^{(i)}$.
Since $\sum_{\nu'\in\Z^8}|\lambda_{\nu'}|\ll(\log X)^{O(1)}$ and
the kernels and coefficients are bounded, the Fourier sums
converge absolutely. Splitting $f=\sum_{i=0}^2f^{(i)}$ and applying
Lemma~\ref{l:cauchy-reduction} gives \eqref{eq:bilinear-reduction};
the diagonal term $X^{-\gamma+o(1)}$ is absorbed into
$(\log X)^{-L}$.
\end{proof}

\subsection{Auxiliary lattice estimates.}\label{s:proj}

For $\mathfrak u\in\proj_q$, let $\lambda_{\mathfrak u}$ denote
the length of the shortest nonzero vector in $\Lambda_{\mathfrak u}$.
Counting the classes first modulo prime powers gives
\[
 \mathfrak h(q):=\#\proj_q=q\prod_{p\mid q}(1+1/p).
\]

The following planar lattice estimates are due to Widmer
\cite[Lemma~4.4 and Theorem~5.4]{Widmer}. A lattice of
determinant $m$ and successive minima $\lambda_1,\lambda_2$ admits
a reduced basis with lengths $\asymp\lambda_i$ and
$\lambda_1\lambda_2\asymp m$. The coordinates of any lattice point of length
$\le H$ in this basis are $O(H/\lambda_i)$. If the disk contains
two independent lattice vectors, then $\lambda_2\le H$, and
$(1+H/\lambda_1)(1+H/\lambda_2)$ is $O(H^2/m)$.
For a disk of radius $H$, possibly intersected with a strip, the
number of lattice points equals the area divided by $m$ up to
$O(1+H/\lambda_1)$, since the boundary consists of a bounded number
of arcs and line segments of length $O(H)$.

\begin{lemma}\label{l:prim}
Suppose $q$ has a bounded number of distinct prime factors, each of
exponent at most three. Let $V_{q,\mathfrak u}$ count primitive vectors of
length $\le\sqrt Y$ in class $\mathfrak u$. Then
\begin{align}
 V_{q,\mathfrak u}&\ll 1+Y/q,\qquad
 \#\{\mathfrak u\in\proj_q:\lambda_{\mathfrak u}\le H\}\ll H^2,\label{eq:V}\\
 \sum_{\mathfrak u\in\proj_q}\left|V_{q,\mathfrak u}-
       \frac{\pi Y}{\zeta(2)\mathfrak h(q)}\right|^2
       &\ll Y\log^3(2qY)\qquad(1\le q\le Y).\label{eq:V2}
\end{align}
\end{lemma}

\begin{proof}
The first bound in \eqref{eq:V} follows from the reduced basis
estimate when the disk contains two independent lattice vectors.
Otherwise all points lie on a single line through the origin, which
contains at most two primitive integral vectors.
If a shortest vector is $kz$ with $z$ primitive and $k>0$, then
$\mathfrak u$ is determined modulo $q/(k,q)$ and has
$\mathfrak h(q)/\mathfrak h(q/(k,q))\ll(k,q)$ possible lifts.
Summing over $z$ and $k$, we find that the number of classes is
$\ll H^2\sum_{1\le k\le H}(k,q)/k^2\ll H^2$, where we group the terms
according to $(k,q)$ and use $\tau(q)\ll1$.

For \eqref{eq:V2} we apply the disk estimate to the nonzero
points and impose primitivity by M\"obius inversion with variable $d$.
For $g=(d,q)$, the condition $dz\in\Lambda_{\mathfrak u}$ is equivalent to
$z\in\Lambda_{\mathfrak u\bmod q/g}$.
The latter lattice has shortest length at least $\lambda_{\mathfrak u}/g$,
since multiplication by $g$ maps it into $\Lambda_{\mathfrak u}$.
Thus only $d/g\le\sqrt Y/\lambda_{\mathfrak u}$ can contribute. For each $g\mid q$
the errors in the lattice point count sum to
$O((\sqrt Y/\lambda_{\mathfrak u})\log(2Y))$. The error from extending the main
term to infinity is
\[
 \ll \frac{Y}{qg}\sum_{j>\sqrt Y/\lambda_{\mathfrak u}}j^{-2}
       \ll \frac{\sqrt Y}{\lambda_{\mathfrak u}},
\]
where $\lambda_{\mathfrak u}^2\ll q$. The extended main term is
\[
 \frac{\pi Y}{q}\sum_{d\ge1}\frac{\mu(d)(d,q)}{d^2}
             =\frac{\pi Y}{\zeta(2)\mathfrak h(q)} .
\]
By \eqref{eq:V}, summing dyadically gives
$\sum_{\mathfrak u\in\proj_q}\lambda_{\mathfrak u}^{-2}\ll\log(2q)$, proving \eqref{eq:V2}.
\end{proof}

\begin{lemma}\label{l:PL}
Let $\mathcal Q_1,\ldots,\mathcal Q_k$ be disjoint sets of primes,
where $k$ is fixed. Each set has its own scale $P\ge X^{c_0}$
and contains $\gg P/\log X$ primes in $[P,2P)$, where $c_0>0$ is fixed.
Choose $p_j\in\mathcal Q_j$ independently and uniformly, and write
$g=\prod_{j=1}^k p_j$. At each step let $m$ denote the product of the
cubes of the primes already chosen. Suppose that
\begin{equation}\label{eq:PLrange}
             mP^6\ll D X^{-c_0},\qquad D\le X^{O(1)} .
\end{equation}
For fixed coefficients $|\alpha_z|,|\beta_w|\le1$ on primitive vectors
of length $\ll\sqrt D$, independent of the choices, there is $c>0$ with
\begin{equation}\label{eq:PL}
 \begin{aligned}
 &\frac1{\prod_{j=1}^k\#\mathcal Q_j}
   \sum_{\substack{p_j\in\mathcal Q_j\ (1\le j\le k)\\g=\prod_{j=1}^k p_j}}
   \biggl|g^3\sum_{\substack{z,w\in\Z[\ii]\\
                  (x,y)=(u,v)=1}}
                    \alpha_z\beta_w\ind_{g^3\mid[z,w]}\\
 &\hspace{35mm}
       -\sum_{\substack{z\in\Z[\ii]\\(x,y)=1}}\alpha_z
        \sum_{\substack{w\in\Z[\ii]\\(u,v)=1}}\beta_w\biggr|
       \ll D^2X^{-c}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Let $Y$ be a sufficiently large fixed multiple of $D$. For a sequence
$|b_z|\le1$ on the primitive points in the disk of radius $\sqrt Y$,
write
\[
 B_m(\mathfrak u)=\sum_{\substack{z\in\Z[\ii],\ |z|\le\sqrt Y\\
                  (x,y)=1,\ [z]_m=\mathfrak u}}b_z,\qquad
 \mathcal V_m=\mathfrak h(m)\sum_{\mathfrak u\in\proj_m}|B_m(\mathfrak u)|^2
       -\biggl|\sum_{\substack{z\in\Z[\ii],\ |z|\le\sqrt Y\\
                              (x,y)=1}} b_z\biggr|^2 .
\]
Given the earlier choices, suppose the next prime is drawn from
a set $\mathcal P$ of size $n$. Let $B_p(\mathfrak u,t)$ denote the sum
defining $B_m(\mathfrak u)$ with the additional restriction $[z]_{p^3}=t$.
Since $(m,p)=1$,
\begin{align}
 \frac1n\sum_{p\in\mathcal P}(\mathcal V_{mp^3}-\mathcal V_m)
 &=\mathfrak h(m)\sum_{\mathfrak u\in\proj_m}\frac1n\sum_{p\in\mathcal P}\mathfrak h(p^3)
           \sum_{t\in\proj_{p^3}}\left|B_p(\mathfrak u,t)-B_m(\mathfrak u)/\mathfrak h(p^3)\right|^2
             \nonumber\\
 &\ll Y^2\big(n^{-1}+P^3\sqrt{m/Y}\log^2(2XY)\big).
 \label{eq:PLstep}
\end{align}
To prove the inequality, fix $\mathfrak u$, let $G_0=Y/\mathfrak h(m)$
and give each primitive point in this class mass $1/G_0$.
For each $p$, we pull back functions of mean zero on $\proj_{p^3}$,
equipped with the uniform probability measure, by
$J_p F(z)=F([z]_{p^3})$. Write
\[
 E_{\mathfrak u,q}^2=\sum_{t\in\proj_q}
  \left|V_{mq,(\mathfrak u,t)}-\frac{\pi Y}{\zeta(2)\mathfrak h(m)\mathfrak h(q)}\right|^2,
       \qquad q=\lcm(p^3,p'^3).
\]
Here $(\mathfrak u,t)$ denotes the class given by the Chinese remainder
theorem. We claim that
\[
 \|J_p^*J_{p'}\|\ll\ind_{p=p'}+P^3 E_{\mathfrak u,q}/G_0 .
\]
When $p\ne p'$ the constant term vanishes because both functions
have mean zero. If both have norm one, the norm of their tensor
product with respect to counting measure is
$\sqrt{\mathfrak h(p^3)\mathfrak h(p'^3)}\ll P^3$.
When $p=p'$ the constant term is bounded and the corresponding norm
of the pointwise product is at most $\mathfrak h(p^3)$.
In both cases Cauchy's inequality bounds the error as claimed.

Let $J_*((F_p)_p)=n^{-1/2}\sum_{p\in\mathcal P} J_p F_p$ on the Hilbert direct sum.
By the triangle inequality in each component, the norm of the block
matrix $J_*^*J_*$ is at most the operator norm of the scalar matrix
whose entries are the norms of the blocks. Taking the Frobenius norm
of the error matrix, we obtain
\[
 \|J_*\|^2\ll n^{-1}+\frac{P^3}{G_0}
       \biggl(n^{-2}\sum_{p,p'\in\mathcal P} E_{\mathfrak u,\lcm(p^3,p'^3)}^2\biggr)^{1/2}.
\]
Here $\|b\|^2\le V_{m,\mathfrak u}/G_0\ll1$ by \eqref{eq:V}. The adjoint
satisfies
\[
 J_p^*b(t)=\frac{\mathfrak h(p^3)}{G_0}
           \big(B_p(\mathfrak u,t)-B_m(\mathfrak u)/\mathfrak h(p^3)\big).
\]
Consequently the first line of \eqref{eq:PLstep} equals
$\mathfrak h(m)G_0^2\sum_{\mathfrak u\in\proj_m}\|J_*^*b\|^2$, with the operators formed
separately for each $\mathfrak u$. Since $mq\ll mP^6<Y$, \eqref{eq:V2} gives
$\sum_{\mathfrak u\in\proj_m} E_{\mathfrak u,q}^2\ll Y\log^3(2XY)$. Applying Cauchy's inequality in
$\mathfrak u$ and using $\mathfrak h(m)\asymp m$ proves \eqref{eq:PLstep}.

Starting with $\mathcal V_1=0$, we sum the conditional estimates.
By hypothesis, both $n^{-1}$ and $P^3\sqrt{m/Y}$ save a fixed power.
Thus, for each of the two sequences,
\[
 \frac1{\prod_{j=1}^k\#\mathcal Q_j}
 \sum_{\substack{p_j\in\mathcal Q_j\ (1\le j\le k)\\g=\prod_{j=1}^k p_j}}
                  \mathcal V_{g^3}\ll D^2X^{-c}.
\] With $\mathfrak h(g^3)$ in place of $g^3$,
the difference in \eqref{eq:PL} is the sum over classes of the
products of the two centered sums, multiplied by $\mathfrak h(g^3)$.
We apply Cauchy's inequality first over the classes and then over
$g$. Since $g^3/\mathfrak h(g^3)=1+O(X^{-c_0})$, this proves
\eqref{eq:PL}.
\end{proof}

\subsection{Auxiliary character estimates.}\label{s:arithmetic}

Throughout this subsection the lengths are at most $X^{C_*}$
for fixed $C_*$.

For $w\in U_q$ and positive $A,B'$ one has
\begin{equation}\label{eq:ratio}
 \#\{1\le a\le A,\ 1\le b\le B':(a,b)=1,\ a\equiv wb\bmod q\}
                 \ll 1+AB'/q .
\end{equation}
Scaling the coordinates by $1/A,1/B'$ gives a lattice of
determinant $q/(AB')$ in a fixed box. If the box contains two
independent lattice vectors, the reduced basis estimate of
Subsection~\ref{s:proj} gives $O(AB'/q)$ points, including imprimitive
points. Otherwise all the original vectors are collinear and at most
two are primitive. The same argument applies to a parallelogram centered at the
origin after an invertible linear change of coordinates.

Let $X^{b_*}\le V,K\le X^{C_*}$ with $b_*>0$. Fix an integer $j$
such that $b_*j>2C_*+2$. For $|c_k|\le1$ independent of $v$ and
every fixed $\xi>0$,
\begin{equation}\label{eq:max}
 \frac1V\sum_{v\sim V}\ \max_{\substack{\psi\bmod v\\\cond(\psi)>X^\xi}}
       |\frac1K\sum_{k\sim K}c_k\psi(k)|^2\ll X^{-\xi/j+o(1)} .
\end{equation}
An empty maximum is zero. We use the multiplicative large sieve
as stated by Iwaniec and Kowalski \cite[Theorem~7.13]{IK}, omitting
the factor $d/\varphi(d)\ge1$ on its left side.

For a character of conductor $d$, write $v=md$. We fix $m$ and
incorporate the condition $(k,m)=1$ into the coefficients. Their
$j$-fold multiplicative convolution has length $O_j(K^j)$ and,
by the divisor bound of fixed order, the sum of the squares of
its absolute values is $\ll K^j X^{o(1)}$.
The large sieve with $Q=2V$ gives
\[
 \sum_{1\le d\le 2V/m}\ \sideset{}{^*}\sum_{\psi\bmod d}
 \biggl|\frac1K\sum_{k\sim K} c_k\ind_{(k,m)=1}\psi(k)\biggr|^{2j}
      \ll \frac{V^2+K^j}{K^j} X^{o(1)}=X^{o(1)} .
\]
The star denotes a sum over primitive characters, each of which
has a unique lift to modulus $md$. Summing over $m\le2VX^{-\xi}$,
dividing by $V$ and applying the power mean inequality gives
\eqref{eq:max}.

For $H\ge1$,
\begin{equation}\label{eq:cubecount}
 \#\{\psi\bmod v:\cond(\psi^3)\le H\}
    \le 3^{\omega(v)+1}\sum_{\substack{d\mid v\\d\le H}}\varphi(d)
    \le H X^{o(1)} .
\end{equation}
Indeed, the kernel of cubing on the character group has order at
most three at each prime power and is trivial at powers of two,
where the character group has no nontrivial elements of odd order.
Counting the possible cubes by their primitive conductors gives
the stated bound.

\begin{lemma}\label{l:CA3}
For the above $V,K$, suppose $\|F_v\|_\infty\le1$ on $U_v$ and
$\frac1V\sum_{v\sim V}\max_{\chi\bmod v}|\widehat F_v(\chi)|^2\ll X^{-\sigma}$
for a fixed $\sigma>0$. There is $\sigma_1>0$ depending only on
$b_*,C_*,\sigma$ such that
\begin{equation}\label{eq:CA3}
 \frac1V\sum_{v\sim V}\frac1{K^2}\sum_{k,k'\sim K}\frac1{\varphi(v)}\sum_{x\in U_v}
 \biggl|\frac1K\sum_{\substack{r\sim K\\(r,v)=1}}
 F_v(x k^3/r^3)\overline{F_v(x k'^3/r^3)}\biggr|^2
                   \ll X^{-\sigma_1}.
\end{equation}
\end{lemma}

\begin{proof}
We first choose $0<\xi_2<\sigma/4$ and then
$0<\xi_1<\min(\sigma/4,\xi_2/(2j))$. For each pair of indices
write $P_{k,k'}(x)=F_v(xk^3)\overline{F_v(xk'^3)}$.
Averaging over $r$ multiplies the Fourier coefficient at $\chi$ by
$\frac1K\sum_{r\sim K}\bar\chi^3(r)$. For $\cond(\chi^3)>X^{\xi_1}$,
Parseval's identity, the bound $\sum_{\chi\bmod v}|\widehat P_{k,k'}(\chi)|^2\le1$
and \eqref{eq:max} applied to the cubes give a total contribution
$\ll X^{-\xi_1/j+o(1)}$.

For each remaining $\chi$ let
$c_\psi=\widehat F_v(\psi)\overline{\widehat F_v(\psi\bar\chi)}$.
When $k,k'$ are units the Fourier coefficient of $P_{k,k'}$ is
$\chi^3(k')\sum_{\psi\bmod v} c_\psi\psi^3(k)\bar\psi^3(k')$.
If either argument is a nonunit, both sides vanish. Squaring and
averaging, we obtain
\[
 \frac1{K^2}\sum_{k,k'\sim K}|\widehat P_{k,k'}(\chi)|^2
   =\sum_{\psi,\psi'\bmod v}c_\psi\bar c_{\psi'}
                     |\frac1K\sum_{k\sim K}(\psi\bar\psi')^3(k)|^2 .
\]
Cauchy's inequality gives $\sum_{\psi\bmod v}|c_\psi|\le1$.
When $\cond((\psi\bar\psi')^3)>X^{\xi_2}$, we bound the squared
average on the right by its maximum over this range. In the other
range, for each $\psi$ there are at most $X^{\xi_2+o(1)}$ choices
of $\psi'$ by \eqref{eq:cubecount}, and
$|c_{\psi'}|\le\max_{\psi\bmod v}|\widehat F_v(\psi)|^2$.
There are at most $X^{\xi_1+o(1)}$ remaining $\chi$ for each $v$.
Averaging over $v$ and applying \eqref{eq:max} again, we see that
the left side of \eqref{eq:CA3} is
\[
 \ll X^{o(1)}\big(X^{-\xi_1/j}
                   +X^{\xi_1-\xi_2/j}+X^{\xi_1+\xi_2-\sigma}\big).
\]
All three exponents are negative.
\end{proof}

\begin{lemma}\label{l:cubic}
Let $t\sim T_1$ and $w\sim T_2$ run over squarefree integers all
of whose prime factors are $1\bmod3$. For each $t$ choose a primitive
cubic character $\theta_t$ of conductor $t$, and choose the characters
in the second family independently in the same way. With respect
to counting measure, we have
\begin{equation}\label{eq:cubic}
 \left\|\big(\overline{\theta_t(w)}\theta_w(t)\big)_{t,w}\right\|_{2\to2}
 \ll X^{o(1)}\big(T_1^{1/2}+T_2^{1/2}+(T_1T_2)^{1/3}\big).
\end{equation}
\end{lemma}

\begin{proof}
Choose primary Eisenstein integers $\pi_t,\pi_w$ congruent to one
modulo $3$, of norms $t,w$, with $\theta_t(n)=(n/\pi_t)_3$
and likewise for $w$.
For each rational prime $p\equiv1\bmod3$ the two conjugate primes
above $p$ give the two nonprincipal cubic characters on
$\mathbb F_p^\times$. Multiplication and the Chinese remainder theorem
give the desired squarefree elements.

For $(t,w)=1$, write $A_0=(\pi_w/\pi_t)_3$ and
$B_0=(\bar\pi_w/\pi_t)_3$. Cubic reciprocity
\cite[(3.1)]{DFDS} gives $\theta_t(w)=A_0 B_0$ and
$\theta_w(t)=A_0\overline{B_0}$, whence
\[
       \overline{\theta_t(w)}\theta_w(t)=
       |A_0|^2\overline{B_0}^{\,2}=B_0.
\]
Heath-Brown's cubic large sieve \cite[Theorem 2]{HBc}, in the form
\cite[Theorem 3.12]{DFDS}, bounds the norm of the full matrix
$((\bar\pi_w/\pi_t)_3)_{t,w}$ by the right side of \eqref{eq:cubic}.
Indeed, the primary elements in the two sets are squarefree, with
norms below $2T_1$ and $2T_2$, respectively, and no element occurs
twice in either set.
Since the symbol may be nonzero when $(t,w)>1$, we impose
coprimality over the rational integers by inserting
$\sum_{d\mid t,w}\mu(d)$ in the bilinear form. For sequences $a_t,b_w$
on the two index sets in Lemma~\ref{l:cubic}, extended by zero outside
those sets, the sum over $d$ of the products of the restricted norms
is at most
\[
 \biggl(\sum_{t\sim T_1}\tau(t)|a_t|^2\biggr)^{1/2}
 \biggl(\sum_{w\sim T_2}\tau(w)|b_w|^2\biggr)^{1/2}.
\]
The divisor bound proves \eqref{eq:cubic}.
\end{proof}

\section{The determinant estimate}\label{s:GE}

We prove the determinant estimate in Proposition~\ref{p:ge}, which
controls the two contributions from characters of large conductor
in Proposition~\ref{p:bilinear-reduction}.

We use the conventions of Section~\ref{s:BA}
for functions on unit groups. All variables in dyadic sums below are
integers. Let
\[
 0<b_*<1/4,\qquad 0<10\lambda<b_*,\qquad
 X^{b_*}\le A\le X,\qquad K=X^\lambda,\qquad N=AK^3 .
\]
Write $v_p(n)$ for the exponent of $p$ in a nonzero integer $n$
and define $P_2(n)=\prod_{p^j\parallel |n|,\ j\ge2}p^j$.
For each nonzero integer $n$, let $f_n$ be a function on $U_{|n|}$
with $\|f_n\|_\infty\le1$. We assume that it vanishes identically unless
\begin{equation}\label{eq:GE1}
       AX^{-\eps}\le|n|\le AX^\eps,\qquad P_2(n)\le X^\eps.
\end{equation}
For primitive vectors $z,w\in\Z[\ii]$ define
\begin{equation}\label{eq:GE2}
 \mathcal T(z,w)=K^2\!\!\sum_{\substack{\ell\sim K\ {\rm prime},\,n\in\Z\\
                                     [z,w]=\ell^3n\ne0}}
                   \beta_\ell f_n(\rho_{|n|}(z,w)),\qquad
                            |\beta_\ell|\le1 .
\end{equation}
For fixed $n$, the function $f_n$ is independent
of $\ell$.

\begin{prop}\label{p:ge}
Suppose one of the following conditions holds.
\begin{enumerate}
\item[\textup{(i)}] For a fixed $\sigma>0$,
$\sum_{n\in\Z\setminus\{0\}}\max_{\chi\bmod |n|}
|\widehat f_n(\chi)|^2\le A X^{-\sigma}$.
\item[\textup{(ii)}] For some fixed $0<\kappa_0<b_*/10$, each
$n\in\Z\setminus\{0\}$ and each $\chi\bmod |n|$,
\[
  \widehat f_n(\chi)\ne0\quad\Longrightarrow\quad
            \cond(\chi)>X^{\kappa_0},\qquad \cond(\chi^3)\le X^\kappa ,
\]
where $0<\kappa$ is sufficiently small in terms of $b_*,\lambda,\kappa_0$.
\end{enumerate}
There are $\eps_0,\delta_0>0$, depending only on
$b_*,\lambda,\sigma$ in \textup{(i)} and on
$b_*,\lambda,\kappa_0,\kappa$ in \textup{(ii)}, such that for $0<\eps\le\eps_0$
and arbitrary functions $c_1,c_2:\Z[\ii]\to\mathbb C$ with $|c_1|,|c_2|\le1$,
supported on vectors of length in
$[\sqrt N X^{-\eps},\sqrt N X^\eps]$,
\begin{equation}\label{eq:GE3}
 \Bigl|\sum_{\substack{z,w\in\Z[\ii]\\(x,y)=(u,v)=1}}c_1(z)c_2(w)\mathcal T(z,w)\Bigr|
                  \ll N^2X^{-\delta_0}.
\end{equation}
\end{prop}

After Cauchy's inequality, we fix the three pairwise determinants
and eliminate one of the vectors. The resulting arithmetic sums
are estimated separately under hypotheses \textup{(i)} and \textup{(ii)}.

\subsection{Cauchy's inequality and exceptional determinants.}\label{ss:det-cauchy}
Let $0\le W_3\le1$ be a smooth function equal to one on the support
of the second coefficient and supported on the annulus enlarged by
factors $1/2$ and $2$. We may choose it so that, in the variable
$z_3/\sqrt N$, its derivatives of order $j$ are $O_j(X^{j\eps})$.
By Cauchy's inequality in $w$, the square of the left side of
\eqref{eq:GE3} is
\[
 \ll NX^{2\eps}\sum_{\substack{z_3\in\Z[\ii]\\(x_3,y_3)=1}}W_3(z_3)
            \Bigl|\sum_{\substack{z_2\in\Z[\ii]\\(x_2,y_2)=1}} c_1(z_2)\mathcal T(z_2,z_3)\Bigr|^2 .
\]
Expanding the square, we see that it suffices to prove, for
$|h(z_1,z_2)|\le1$ supported on the two original annuli,
\begin{equation}\label{eq:GE4}
 \frac1{N^3}\Bigl|\sum_{\substack{z_1,z_2,z_3\in\Z[\ii]\\(x_j,y_j)=1\\(j=1,2,3)}}
 h(z_1,z_2)W_3(z_3)
        \mathcal T(z_2,z_3)\overline{\mathcal T(z_1,z_3)}\Bigr|
                 \ll X^{-\delta'}
\end{equation}
with $\delta'>2\eps$ by a fixed margin. Reversing the order of the
vectors in the conjugate factor replaces $f_n(x)$ by
$\overline{f_{-n}(x^{-1})}$. This conjugates the Fourier coefficients
and changes the sign of $n$, so both hypotheses are preserved. Write
\[
 \Delta_1=[z_2,z_3]=\ell^3n_1,\qquad
 \Delta_2=[z_3,z_1]=r^3n_2,\qquad \Delta_3=[z_1,z_2].
\]

Let $0<\tau<\lambda/10$ and choose $\eps$ sufficiently small in terms
of $\tau$. Throughout this section we write $P=X^\tau$, $H=X^\eps$
and assume $H\le P$. Consider the three exceptional sets
\begin{equation}\label{eq:GE5}
 |\Delta_3|<NX^{-\tau},\qquad
       (\Delta_1,\Delta_2)>X^\tau,\qquad \ell=r .
\end{equation}
\begin{lemma}\label{l:det-exceptions}
The contribution of the union of the sets in \eqref{eq:GE5} to \eqref{eq:GE4} is
\begin{equation}\label{eq:GE5error}
 \ll H^8
       \left(X^{-\tau}+K^{-1}+\sqrt{K^3/A}\right).
\end{equation}
\end{lemma}

\begin{proof}
Consider the first condition in \eqref{eq:GE5}. For fixed $z_3,\ell,r$,
the vector $z_2$ lies in a lattice of index $\ell^3$, so there are
$\ll AH^2+\sqrt N H+1\ll AH^2$ choices for it.
Once $z_2$ is fixed, the vector $z_1$ lies in a lattice of index $r^3$
and in the intersection of a disk of radius $O(\sqrt N X^\eps)$
with a strip of width $O(\sqrt N X^{-\tau+\eps})$. Since the intersection
has area $O(NH^2/P)$ and every nonzero lattice vector has length
at least one, the lattice estimate used in Lemma~\ref{l:prim} gives
$\ll AH^2/P+\sqrt N H+1$ choices. Multiplying by the
$O(NX^{2\eps})$ choices of $z_3$, the $O(K^2)$ pairs of primes
and the factor $K^4/N^3$ gives the required bound.

For the other two conditions we fix $z_3,\Delta_1,\Delta_2$.
Each of $z_1,z_2$ then lies on a line with spacing $|z_3|$ between
successive lattice points, giving $O(H^2)$ possibilities for each.
When $\ell=r$, there are only $O(K)$ pairs of primes. With $O(NH^2)$
choices for $z_3$, $O(AH)$ for each $n_i$ and $O(H^4)$ for the pair
of points on the two lines, the contribution is $O(H^8/K)$.
For distinct primes, the terms with $\ell\mid n_2$ or $r\mid n_1$
contribute $\ll H^8/K$, as we see by counting multiples in
$|n_i|\le AX^\eps$. Otherwise $(\Delta_1,\Delta_2)=(n_1,n_2)$,
and we sum over common divisors using
$\sum_{\substack{m\in\Z\\m>X^\tau}}m^{-2}\ll X^{-\tau}$. This proves
\eqref{eq:GE5error}.

\end{proof}

Since $X^\tau<K$, neither $\ell\mid n_2$ nor $r\mid n_1$ occurs
among the remaining terms.

\subsection{Reduction to arithmetic sums.}\label{ss:det-reduction}

Since $z_3$ is primitive, we may complete it to a unimodular basis.
In this basis we see that $(\Delta_1,\Delta_2)$ divides $\Delta_3$.
By cyclic permutation, all three pairs have the same greatest common
divisor $g$. Thus, on writing $\Delta_i=gD_i$, the $D_i$ are pairwise
coprime, $g\le X^\tau$ and $g\mid n_1,n_2$. Write
\[
       D_1=u a\ell^3,\qquad D_2=v b r^3,\qquad D_3=d .
\]
Until the end of Subsection~\ref{s:CU}, $u,v$ denote signed integers.
Here $u$ has the sign of $n_1$ and its absolute value is the part of
$n_1/g$ supported on primes dividing $g$, leaving a factor $a>0$.
We define $v,b$ similarly. Then $(ab,g)=(u,v)=1$ and
$1\le|u|,|v|\le X^\eps$, since each prime extracted in this way
occurs to exponent at least two in the original $n_i$.

Fix $g,u,v$ and the sign of $d$. Set
\begin{equation}\label{eq:Nd}
 W_0=g|uv|,\qquad N_d=|d|\prod_{p\mid d}p^{v_p(W_0)},\qquad
             t=D_1/D_2\bmod N_d .
\end{equation}
As $(D_1D_2,d)=1$, $t\in U_{N_d}$. We have
$NX^{-2\tau}\le |d|\ll NX^{2\eps}$ and
$|d|\le N_d\le |d|X^{\tau+2\eps}$.
We also fix the residues of $a,b,\ell,r$ modulo $W_0$ and the ratios
$\rho_{g|u|}(z_2,z_3)$ and $\rho_{g|v|}(z_3,z_1)$. Including the
choices of $g,u,v$, there are at most $X^{O(\tau+\eps)}$ possibilities.

For $A/(2P^3)\le A_i\le AP$, consider the normalized sums
\begin{equation}\label{eq:GE8}
 \begin{aligned}
 S_d={}&\frac1{A_1A_2K^2}
 \sum_{\substack{a\sim A_1,\ b\sim A_2\\\ell,r\sim K\\
                  (uvab\ell r,d)=(a,b)=1}}
 \alpha_a\gamma_b\beta_\ell\beta'_r
  F_a\!\left(-\frac{d}{vbr^3}\right)
 H_b\!\left(-\frac{ua\ell^3}{d}\right)
 G_d\!\left(\frac{ua\ell^3}{vbr^3}\right).
 \end{aligned}
\end{equation}
Here $F_a,H_b,G_d$ are functions on $U_a,U_b,U_{N_d}$, respectively.

\begin{lemma}\label{l:det-reduction}
There are families of sums \eqref{eq:GE8}, indexed by the fixed local
data, dyadic intervals and Fourier modes, such that
\begin{equation}\label{eq:det-reduction}
 \text{left side of \eqref{eq:GE4}}\ll H^8(P^{-1}+K^{-1}+\sqrt{K^3/A})
           +P^{83}X^{o(1)}(\mathcal M+P^2/K),
\end{equation}
where $\mathcal M$ is the supremum of
$N^{-1}\sum_{d\in\Z\setminus\{0\}}|S_d|$ over these families.
For each family, the four coefficients are
bounded by one and independent of $d$. Each incorporates the
restrictions on its own variable, and the last two vanish outside
the primes. The functions $F_a,H_b$ are bounded by one and fixed as $d$ varies.
The functions $G_d$ are bounded by one and may depend on $d$.

The sums vanish unless $d$ has the prescribed sign,
$NP^{-2}\le |d|\ll NH^2$ and $(uv,d)=1$. Moreover,
\begin{equation}\label{eq:GE7}
 \max_{\chi\bmod b}|\widehat H_b(\chi)|
       \le g|v|\,\max_{\psi\bmod g|v|b}|\widehat f_{-gvb}(\psi)|.
\end{equation}
Every character with a nonzero Fourier coefficient in $H_b$
lifts to a character with a nonzero coefficient in $f_{-gvb}$;
the corresponding assertion holds for $F_a$ and $f_{gua}$.
\end{lemma}

\begin{proof}
The identity $D_1z_1+D_2z_2+d z_3=0$ gives
\begin{equation}\label{eq:GE6}
 z_3=-\frac{D_1z_1+D_2z_2}{d},\qquad
 \rho_a(z_2,z_3)=-d/D_2,\qquad
 \rho_b(z_3,z_1)=-D_1/d .
\end{equation}
Conversely, if $[z_1,z_2]=gd$, the vector $z_3$ given by this
formula has the prescribed determinants $\Delta_1,\Delta_2$ whenever
it is integral. The condition for integrality is
$tz_1+z_2\equiv0\bmod |d|$.

To check the remaining local conditions on $z_3$, it suffices to
know $d,t,z_1,z_2$ and the data already fixed. If $p\mid W_0$ and
$p\nmid d$, the four residues determine $D_1,D_2\bmod p^{v_p(W_0)}$
and we can divide by $d$ directly. If $p\mid(d,W_0)$, division by
$d$ requires $v_p(d)$ additional powers of $p$, which the modulus
$N_d$ in \eqref{eq:Nd} supplies. Indeed,
\[
 v_p(N_d)=v_p(d)+v_p(W_0),\qquad
 z_3\equiv -D_2\frac{tz_1+z_2}{d}\pmod{p^{v_p(W_0)}} .
\]
For any integer representative of $t$, the difference $D_1-D_2t$
is divisible by $N_d$, so $(D_1-D_2t)/d$ is an integer divisible by
$p^{v_p(W_0)}$. Since $d$ divides both coordinates of $tz_1+z_2$,
the quotient in the congruence is integral, and the congruence
is independent of the representative of $t$.
We can thus check both prescribed ratios and primitivity at every
$p\mid g$. A prime $p\nmid g$ dividing both coordinates of $z_3$
would divide $D_1,D_2$, which is impossible.

For given $d,t$, the rows of the matrix with the first two vectors
as columns lie in the lattice of index $|d|$ defined by
$t x+y\equiv0\bmod|d|$. Both have length $O(\sqrt N H)$, and they
are independent since their determinant is $gd\ne0$. The reduced
basis argument in the proof of \eqref{eq:ratio} gives
$O(NH^2/|d|)$ choices for each row, even counting imprimitive rows,
and hence $O((NH^2/|d|)^2)=O(P^8)$ pairs.

Let $\mathcal U(d,t)$ consist of the pairs $(z_1,z_2)\in\Z[\ii]^2$ of
primitive vectors in the given annuli with $[z_1,z_2]=gd$ satisfying the
integrality and residue conditions above. We expand the weight in
a Fourier series in $\boldsymbol{s}=(a/A,b/A,\ell/K,r/K)$ on the box $[-5H,5H]^4$.
Let $\phi$ be a fixed smooth function supported in $(-4,4)^4$ and
equal to one on $[-2,2]^4$. For each pair define
\[
 \mathcal W(\boldsymbol{s})=\phi(\boldsymbol{s}/H)W_3\left(
       -\frac{N}{d}\big(us_1 s_3^3 z_1+vs_2 s_4^3 z_2\big)\right).
\]
By \eqref{eq:GE6}, this agrees with the original weight on the
intervals in question. Its Fourier coefficients, indexed by
$\nu'\in\Z^4$, are
\[
 \widehat{\mathcal W}(\nu')
 =\frac1{(10H)^4}\int_{[-5H,5H]^4}
    \mathcal W(\boldsymbol{s})\ee(-\nu'\cdot\boldsymbol{s}/(10H))
    \dd s_1\dd s_2\dd s_3\dd s_4.
\]
Define
\[
 G_{d,\nu'}(t)=
 \sum_{(z_1,z_2)\in\mathcal U(d,t)}
          h(z_1,z_2)\widehat{\mathcal W}(\nu').
\]
For nonzero $d$ of the other sign or outside the retained range
specified after \eqref{eq:Nd}, set $G_{d,\nu'}=0$; we also set it
to zero when $(uv,d)>1$. These zero extensions also apply to $S_d$ and to $\mathcal G_d$ below.
On rescaling to a unit box, the argument of $W_3$ divided by
$\sqrt N$, together with its derivatives up to order six, is
$O(P^2 H^6)$. Indeed, $N/|d|\le P^2$, $|u|,|v|\le H$,
$|z_i|/\sqrt N\le H$ and the polynomial has degree four.
The chain rule therefore bounds the derivatives of the weight up to
order six by $O(P^{54})$. Integrating by parts six times in a
coordinate of largest absolute frequency and using the trivial
bound at zero, we obtain
\[
 \sup_{\substack{d\in\Z\setminus\{0\}\\t\in U_{N_d}}}|G_{d,\nu'}(t)|\ll P^{62}(1+\|\nu'\|_\infty)^{-6}.
\]
We write $G_d$ for the function obtained by dividing by this
summable majorant. The four exponential factors depend on
$a,b,\ell,r$, respectively. Since the period is fixed, none of
them depends on $d$.

Since $(a,g|u|)=(b,g|v|)=1$, fixing the components at the small
moduli gives functions $F_a$ on $U_a$ and $H_b$ on $U_b$. Both are
independent of $d$ and bounded in absolute value by one.
If the component at the small modulus in the reversed
factor is $z_0$, then
\[
 \widehat H_b(\chi)=\sum_{\theta\bmod g|v|}
              \overline{\widehat f_{-gvb}(\theta\otimes\chi)}
              \,\theta(z_0).
\]
This proves \eqref{eq:GE7}. Each character with nonzero coefficient has a lift with
nonzero coefficient. The same holds for $F_a$, with $gua$ in place
of $-gvb$. 

We divide the ranges into dyadic intervals $a\sim A_1$, $b\sim A_2$.
Here $A/(2P^3)\le A_i\le AP$, since $AH^{-1}\le|n_i|\le AH$ and
$g|uv|\le P^3$ with $g|u|,g|v|\le P^2$.
For each choice of the data and of the Fourier mode, we obtain
\eqref{eq:GE8}.
We impose $(uvab\ell r,d)=1$ and $(a,b)=1$. Extension by zero
ensures that $(a,r)=(b,\ell)=1$. Together with $\ell\ne r$, these
are precisely the coprimality conditions on the $D_i$, since
$(ab,g)=(u,v)=1$ and $\ell,r>g$. The restrictions \eqref{eq:GE1}
on each signed index and the prescribed residues modulo $W_0$
are included in the corresponding coefficients.
We may now include the terms with $\ell=r$ at a cost of $O(K^{-1})$
in the average. For these terms we use \eqref{eq:GE8} directly,
whether or not there is an admissible vector $z_3$.

The normalization in
\eqref{eq:GE8} introduces the factor
$K^4 A_1 A_2 K^2/N^3\le P^2/N$. There are $O(P^3)$ choices for
$g,u,v$ and the signs, at most $P^{12}$ choices for the four
residues and at most $P^4$ for the two ratios at the small moduli.
The number of dyadic intervals is $X^{o(1)}$. Using the Fourier
bound $O(P^{62})$ and $\#\{d\}\ll NP^2$, we obtain \eqref{eq:det-reduction}.
\end{proof}

It remains to prove, with $c_*>0$ independent of $\tau,\eps$,
\begin{equation}\label{eq:Sgoal}
                        \mathcal M\ll P^{10} X^{-c_*+o(1)} .
\end{equation}

\subsection{Small Fourier coefficients.}\label{s:ND}

\begin{lemma}\label{l:det-small-fourier}
Under hypothesis \textup{(i)} of Proposition~\ref{p:ge}, there is
$c_*>0$, depending only on $b_*,\lambda,\sigma$, such that
\eqref{eq:Sgoal} holds for the families in Lemma~\ref{l:det-reduction},
provided $\tau>0$ is sufficiently small and $0<\eps\le\tau/100$.
\end{lemma}

\begin{proof}
Under hypothesis \textup{(i)}, \eqref{eq:GE7}
and the injectivity of $b\mapsto-gvb$ give
\begin{equation}\label{eq:ND1}
 \|H_b\|_\infty\le1,\qquad
 \frac1{A_2}\sum_{b\sim A_2}\max_{\chi\bmod b}|\widehat H_b(\chi)|^2
      \le (g|v|)^2(A/A_2)X^{-\sigma}\ll P^7 X^{-\sigma}.
\end{equation}
We take $H_b=0$ whenever the restrictions on its index fail,
in particular when $P_2(b)>X^\eps$.

For fixed $d\in\Z\setminus\{0\}$ with $(uv,d)=1$, let $\mathcal D_d$
consist of the triples $(a,b,r)\in\Z_{\ge1}^3$ with
$a\sim A_1$, $b\sim A_2$, $r\sim K$ prime, and
$(abr,d)=(a,b)=1$. We denote the
product of $F_a$ and the three corresponding weights by
$c_d(a,b,r)$, which has modulus at most one. Then
\[
 \begin{aligned}
 S_d={}&\frac1{A_1A_2K}\sum_{(a,b,r)\in\mathcal D_d}c_d(a,b,r)
       \frac1K\sum_{\substack{\ell\sim K\\(\ell,d)=1}}\beta_\ell\\
 &\hspace{13mm}\cdot H_b(-ua\ell^3/d)
                G_d\big((u/v)a\ell^3/(br^3)\big).
 \end{aligned}
\]
We apply Cauchy's inequality in $(a,b,r)$ and expand the inner
square. Grouping the terms according to $x=a/(br^3)\bmod N_d$,
we see that the two factors involving $G_d$ depend only on
$x,\ell,\ell'$ for fixed $d$. Let
\[
 Q_d(x,\ell,\ell')=\frac1{A_1A_2K}\sum_{(a,b,r)\in\mathcal D_d}
      \ind_{a\equiv xbr^3\bmod N_d}
      H_b(-ua\ell^3/d)\overline{H_b(-ua\ell'^3/d)} .
\]
With this notation, $|S_d|^2$ is bounded by a constant times
\[
 \frac1{K^2}\sum_{\substack{\ell,\ell'\sim K\\(\ell\ell',d)=1}}\sum_{x\in U_{N_d}}
 \beta_\ell\bar\beta_{\ell'}G_d((u/v)x\ell^3)
           \overline{G_d((u/v)x\ell'^3)}Q_d(x,\ell,\ell').
\]
A second application of Cauchy's inequality, now in $(\ell,\ell',x)$, gives
\[
 |S_d|^4\ll N_d\,\frac1{K^2}\sum_{\substack{\ell,\ell'\sim K\\(\ell\ell',d)=1}}
              \sum_{x\in U_{N_d}}|Q_d(x,\ell,\ell')|^2 .
\]
Since the summands are
nonnegative, we may extend both prime sums to all integers
$\ell,\ell'\sim K$, even those with a common factor with $d$.
Indeed, $G_d$ no longer occurs, and the only division by $d$
in $Q_d$ is modulo $b$, where $d$ is a unit.
The condition $(a,r)=1$ disappeared with $F_a$ in the first
application of Cauchy's inequality. The extension of $H_b$ by
zero still imposes $(b,\ell)=1$.

We expand the square, denoting the second triple by primed
variables. Since the denominators $br^3,b'r'^3$ are units modulo
$N_d$, there is exactly one common value of $x$ if the ratios
agree, and none otherwise. Summation over $\ell,\ell'$ gives
\begin{equation}\label{eq:ND2}
 \begin{aligned}
 |S_d|^4
 &\ll \frac{N_d}{A_1^2A_2^2K^2}
 \sum_{\substack{a,a'\sim A_1,\ b,b'\sim A_2\\
                  r,r'\sim K\ {\rm prime}\\
                  (abr,d)=(a'b'r',d)=1\\(a,b)=(a',b')=1}}
          \ind_{N_d\mid Z_1}
 \biggl|\frac1K\sum_{\ell\sim K}
       H_b(-ua\ell^3/d)\overline{H_{b'}(-ua'\ell^3/d)}\biggr|^2,\\
 Z_1&=a b'r'^3-a'b r^3 .
 \end{aligned}
\end{equation}
By nonnegativity we may now let $r,r'$ range over all
integers in $[K,2K)$ subject to the indicated coprimalities.

We sum \eqref{eq:ND2} over $d$ and divide by $N$, using
$N_d/N\ll P^5$ and $\#\{d\}\ll NP^2$. When $Z_1=0$, fixing
$a,b',r'$ determines the product $a'br^3$, which has at most
$X^{o(1)}$ factorizations. These terms contribute
\begin{equation}\label{eq:ND3}
       \ll P^7 X^{o(1)}\,\frac{N}{A_1A_2 K}
       \ll P^{13} X^{o(1)}\,\frac{K^2}{A}.
\end{equation}
For $Z_1\ne0$, each sextuple admits at most $X^{o(1)}$ choices of
$d$, since $d\mid Z_1$. Let $J_1=X^\xi$, where $\xi>0$ is sufficiently
small in terms of $b_*,\lambda,\sigma$, and choose $\tau,\eps$
sufficiently small in terms of $\xi$. We first estimate the
contribution from the union of the two sets
\begin{equation}\label{eq:ND4}
       (br^3,b'r'^3)>J_1,\qquad
                         0<|Z_1|<AN/J_1 .
\end{equation}
Comparing valuations at each prime, we have
\[
 (br^3,b'r'^3)\le (b,b')(b,r')^3(r,b')^3(r,r')^3 .
\]
In the first set, at least one of the four greatest common divisors
on the right exceeds $J_1^{1/10}$. For two independent variables
in their dyadic intervals, the proportion of pairs both divisible
by $j$ is $O(j^{-2})$. Summing over the common divisors, we obtain
a contribution $\ll P^5 X^{o(1)}J_1^{-1/10}$.
In the second set, once the other variables are fixed, $a$ lies in
an interval of length $O(AN/(J_1b'r'^3))\ll AP^3/J_1$.
Since $A_1\gg A/P^3$, the contribution is
$\ll P^{11}X^{o(1)}(J_1^{-1}+A^{-1})$.

For the remaining terms, let $e=Z_1/d$.
By \eqref{eq:ND4} and the ranges of $a,b,r,d$,
\[
                   A/(P^2J_1)\ll|e|\ll AP^4 .
\]
Write
\[
 b=b_0m,\quad b'=b'_0m',\qquad
 b_0=\prod_{p\mid b'r'}p^{v_p(b)},\quad
 b'_0=\prod_{p\mid br}p^{v_p(b')}.
\]
Since each prime power is removed in full, $(b_0,m)=(b'_0,m')=1$.
Also $b_0\le P_2(b)(br^3,b'r'^3)$, and similarly for $b'_0$.
Thus $b_0,b'_0\le X^\eps J_1$. Reducing $ed=Z_1$ modulo $m,m'$
respectively gives
\begin{align}
 -ua\ell^3/d&\equiv-ue\ell^3/(b'r'^3)\pmod m,\nonumber\\
 -ua'\ell^3/d&\equiv ue\ell^3/(br^3)\pmod {m'} .
 \label{eq:ND5}
\end{align}
The signs differ because $ed\equiv a b'r'^3\bmod m$ and
$ed\equiv-a'br^3\bmod m'$. The denominators are units by construction,
and $(a,b)=(a',b')=(d,bb')=1$ implies $(e,mm')=1$.

Fix the small moduli $b_0,b'_0$.
For $(m,b_0)=1$ we use the decomposition $U_b=U_{b_0}\times U_m$
and write
\[
 H_{b_0m}(s,y)=\sum_{\eta\bmod b_0}\eta(s)H_{m,\eta}(y),\qquad
 H_{m,\eta}(y)=\frac1{\varphi(b_0)}\sum_{s\in U_{b_0}} H_{b_0m}(s,y)\bar\eta(s).
\]
We take $H_{m,\eta}=0$ if $(m,b_0)>1$. For coprime moduli,
\[
 \|H_{m,\eta}\|_\infty\le1,\qquad
 \widehat H_{m,\eta}(\chi)=\widehat H_{b_0m}(\eta\otimes\chi).
\]
We expand the second factor similarly in characters $\eta'\bmod b'_0$.
By \eqref{eq:ND5}, for fixed $\eta,\eta'$ the only dependence on
$a,a',d$ in the inner average of \eqref{eq:ND2} is through
$\eta(-ua/d)\overline{\eta'(-ua'/d)}$. The weight on $\ell$ becomes
\[
            \zeta_\ell=\eta^3(\ell)\overline{\eta'^3(\ell)}.
\]
Cauchy's inequality in $\eta,\eta'$ bounds the inner square by
$\varphi(b_0)\varphi(b'_0)$ times the sum of the individual squares.
In each square we may omit the preceding character factor since
its modulus is at most one. Each of the two remaining functions
is determined by its modulus and the fixed characters.

It remains to count the possible triples $a,a',d$. For fixed
$b,b',r,r',e$ the congruence $a b'r'^3\equiv a'br^3\bmod |e|$
admits at most
\begin{equation}\label{eq:linearcount}
 (1+A_1/|e|)^2\,|e|\,(br^3,b'r'^3,e)
                      \ll A P^{10} J_1^3
\end{equation}
pairs $a,a'$. Indeed, the image of the corresponding linear map
from $(\Z/|e|\Z)^2$ has index $(br^3,b'r'^3,e)$, which gives the
size of the kernel. The last inequality follows from
$A_1/|e|\ll P^3 J_1$ and $(br^3,b'r'^3)\le J_1$.
Each pair determines $d=Z_1/e$. Counting solutions with $d\mid Z_1$
gives an upper bound for the number with $N_d\mid Z_1$.

Let $V_1=A_2/b_0$, $V_2=A_2/b'_0$ and choose $E_0\asymp AP^4$
so that $E_0\ge2\max(V_1,V_2)$ and $|e|\le E_0$ throughout.
For fixed $b_0,b'_0,\eta,\eta'$ write $H^{(1)}_m=H_{m,\eta}$ and
$H^{(2)}_{m'}=H_{m',\eta'}$, using $b'_0$ in the latter definition.
The remaining contribution to $N^{-1}\sum_{d\in\Z\setminus\{0\}}|S_d|^4$ is
$\ll P^{29}J_1^7$ times the maximum, over these four parameters, of
\begin{equation}\label{eq:ND6}
 \begin{aligned}
 &\frac1{V_1V_2E_0K^2}
 \sum_{\substack{m\sim V_1,\ m'\sim V_2\\
                  e\in\Z,\ 0<|e|\le E_0\\r,r'\sim K\\
                  (m,b'_0m'r')=(m',b_0mr)=(ue,mm')=1}}
 \Biggl|\frac1K\sum_{\ell\sim K}\zeta_\ell
 H^{(1)}_m\!\left(\frac{-u e\ell^3}{b'_0 m' r'^3}\right)
 \overline{H^{(2)}_{m'}\!\left(\frac{u e\ell^3}{b_0 m r^3}\right)}
 \Biggr|^2 .
 \end{aligned}
\end{equation}
In passing to \eqref{eq:ND6}, the factor
$V_1V_2/A_2^2=1/(b_0b'_0)$ absorbs the cost of Cauchy's inequality
over $\eta,\eta'$. The other factors are bounded by
\[
 \frac{P^5 E_0}{A_1^2}\,(A P^{10}J_1^3)
          \Bigl(\sum_{1\le b_0\le X^\eps J_1}\varphi(b_0)\Bigr)^2
       \ll P^{29}J_1^7 .
\]
Here $P^5$ bounds $N_d/N$ up to a constant. The middle factor
comes from \eqref{eq:linearcount}, and the last counts the small
moduli and their characters.

In \eqref{eq:ND6} we retain only the conditions
\[
        (m,b'_0m'r')=(m',b_0mr)=(ue,mm')=1.
\]
The summands are nonnegative, so we may omit all further conditions
linking $r,r'$. For the additional tuples we use the summand in
\eqref{eq:ND6} with $b_0,b'_0$ fixed, without requiring them to
satisfy the product formulas above.

Expanding the square in \eqref{eq:ND6}, we find that the average over $r'$ is
\[
 \frac1K\sum_{\substack{r'\sim K\\(r',m)=1}}H^{(1)}_m(x\ell^3/r'^3)
       \overline{H^{(1)}_m(x\ell'^3/r'^3)},\qquad
             x=-ue/(b'_0m')\bmod m.
\]
We denote this average by $R_m(x;\ell,\ell')$. The average over $r$
is $\overline{R'_{m'}(x';\ell,\ell')}$ with $H^{(2)}_{m'}$ in place
of $H^{(1)}_m$ and $x'=ue/(b_0m)\bmod m'$. The two averages
separate because each remaining condition on $r,r'$ involves
only one of them, although both residues still depend on $e$.

Since $|\zeta_\ell|\le1$, Cauchy's inequality bounds
\eqref{eq:ND6} by
\[
\begin{aligned}
 \frac1{V_1V_2E_0K^2}
 &\Bigl(\sum_{\substack{m\sim V_1,\ m'\sim V_2,\ e\in\Z,\ 0<|e|\le E_0\\
              \ell,\ell'\sim K\\
              (m,b'_0m')=(m',b_0m)=(ue,mm')=1}}
          |R_m(x;\ell,\ell')|^2\Bigr)^{1/2}\\
 &\quad\cdot\Bigl(\sum_{\substack{m\sim V_1,\ m'\sim V_2,\ e\in\Z,\ 0<|e|\le E_0\\
              \ell,\ell'\sim K\\
              (m,b'_0m')=(m',b_0m)=(ue,mm')=1}}
          |R'_{m'}(x';\ell,\ell')|^2\Bigr)^{1/2}.
\end{aligned}
\]
In the first sum we keep only the conditions ensuring
that $x$ is a unit. For fixed $m,m'$, each unit $x$ arises from
at most $1+2E_0/m\le3E_0/m$ values of $e$, since $u$ and $b'_0m'$
are units modulo $m$. After division by $E_0$, the sum is bounded
by a constant times the average over the unit group in
\eqref{eq:CA3}. The same argument applies to the second sum with $m'$.

By the Fourier identity for $H_{m,\eta}$ and \eqref{eq:ND1},
\[
 \frac1{V_1}\sum_{m\sim V_1}\max_{\chi\bmod m}|\widehat H^{(1)}_m(\chi)|^2
       \ll P^7 b_0 X^{-\sigma}\le P^8J_1X^{-\sigma}.
\]
Here the factor $b_0$ arises because the length of summation
changes from $A_2$ to $V_1$. The analogous bound holds for the
second family. Since $V_i\ge A/(2P^4J_1)$, the inequalities
\[
            8\tau+\xi<\sigma/2,\qquad 4\tau+\xi<b_*/2
\]
give a saving of $\sigma/2$ in the exponent of the Fourier bound
and ensure that $V_i\ge X^{b_*/2}$ for large $X$.
Applying Lemma~\ref{l:CA3} with lower exponent $\min(b_*/2,\lambda)$
for the lengths, we deduce that \eqref{eq:ND6} is
$O(X^{-\sigma_1})$ for some $\sigma_1>0$ independent of
$\xi,\tau,\eps$.

Combining \eqref{eq:ND3}, the bounds for \eqref{eq:ND4} and the
estimate for \eqref{eq:ND6}, we obtain
\begin{equation}\label{eq:ND8}
 \frac1N\sum_{d\in\Z\setminus\{0\}} |S_d|^4
   \ll P^{33}X^{o(1)}
    \big(K^2/A+J_1^{-1/10}+A^{-1}+J_1^7 X^{-\sigma_1}\big).
\end{equation}
Choose $0<\xi<\min(\sigma/12,b_*/8,\sigma_1/14)$ and define
\[
  c_*=\tfrac14\min(b_*-2\lambda,\xi/10,b_*,\sigma_1-7\xi).
\]
For sufficiently small $\tau$, H\"older's inequality and
$\#\{d\}/N\ll P^2$ give $\mathcal M\ll P^{10}X^{-c_*+o(1)}$.
This proves \eqref{eq:Sgoal} under hypothesis \textup{(i)}.

\end{proof}

\subsection{Characters whose cubes have small conductor.}\label{s:CU}

\begin{lemma}\label{l:det-cubic}
Under hypothesis \textup{(ii)} of Proposition~\ref{p:ge}, with
$\kappa>0$ sufficiently small in terms of $b_*,\lambda,\kappa_0$,
there is $c_*>0$, depending only on $b_*,\lambda,\kappa_0,\kappa$,
such that the families in Lemma~\ref{l:det-reduction} satisfy
\[
                    \mathcal M\ll P^5X^{-c_*+o(1)}
\]
for sufficiently small $\tau>0$ and $0<\eps\le\tau/100$.
\end{lemma}

\begin{proof}
For each character $\chi$ occurring in the Fourier expansion of
$F_a$ with nonzero coefficient, we have
$\cond(\chi)>X^{\kappa_0}/(g|u|)$ and $\cond(\chi^3)\le X^\kappa$
by the direct product decomposition used in \eqref{eq:GE7}.
The analogous bounds hold for $H_b$. For sufficiently small
$\kappa,\tau,\eps$ we can write, on $U_a$,
\begin{equation}\label{eq:CU1}
 \chi=\chi_0\theta_t,\qquad q_0=\cond(\chi_0)\le9X^\kappa,\qquad
 t=\cond(\theta_t)\ge X^{\kappa_0/2},\qquad q_0t\mid a ,
\end{equation}
where $\chi_0$ is viewed as a primitive character modulo its conductor
and $\theta_t$ is a primitive cubic character of squarefree conductor
supported on primes $1\bmod3$. Indeed, for $p\ne3$ cubing is invertible
on the characters of the principal units. Thus the local conductor
drops under cubing only for a nonprincipal cubic character modulo $p$.
The product of precisely these local components is $\theta_t$.
At $3$, a primitive local character of conductor $3^j$ with $j\ge3$
has cube of conductor $3^{j-1}$. At conductor $9$, the cube of
a cubic character can be principal. The conductor therefore drops
by a factor of at most nine at this prime. This proves the upper
bound for $q_0$, and $q_0t>X^{\kappa_0}/(g|u|)$ gives the lower
bound for $t$.

In the character expansions of $F_a,H_b$ we fix the two primitive
characters of small conductor. There are $O(X^{4\kappa})$ choices,
including the conductors. For fixed $a,b$, the remaining cubic
characters admit at most $X^{o(1)}$ choices by \eqref{eq:cubecount}.
We denote their conductors by $t\mid a,w\mid b$. All Fourier
coefficients are bounded by one.

When $(a,r)=(b,\ell)=1$, the two cubic characters are trivial on
$r^3,\ell^3$. We absorb the values of the fixed characters on these
cubes into $\beta'_r,\beta_\ell$. Denoting the fixed characters by
$\chi_0,\chi'_0$, respectively, we obtain the new coefficients
\[
 \beta_\ell(\chi'_0)^3(\ell),\qquad
                    \beta'_r\overline{\chi_0^3(r)} .
\]
We extend the sum to include the terms with $r\mid a$ or $\ell\mid b$.
Given $r$, there are $O(A_1/K+1)$ multiples of $r$ in the
$a$-interval, and similarly for $\ell$ in the other interval.
For each $d$ the total error, summed over the characters of small
conductor, is $\ll X^{4\kappa+o(1)}(K^{-1}+P^3/A)$.
The small conductors are less than $K$, and the two prime weights
are independent of $a,b,d$. We retain $(ab\ell r,d)=(a,b)=1$.

For fixed $d$, the factors $\theta_t(-d/v),\theta_w(-u/d)$ occur
separately in the two coefficients. The fixed characters likewise
give separate factors in $a$ and $b$. The part depending jointly
on the two variables is
\begin{equation}\label{eq:CU2}
 \begin{gathered}
 \overline{\theta_t(b)}\theta_w(a)\,
           \mathcal G_d\big(ua/(vb)\big),\\
 \mathcal G_d(x)=\frac1{K^2}\sum_{\substack{\ell,r\sim K\\(\ell r,d)=1}}
                      \beta_\ell\beta'_r G_d(x\ell^3/r^3).
 \end{gathered}
\end{equation}
In this subsection we choose $\xi=\kappa_0/40$ independently of
Subsection~\ref{s:ND} and before fixing $\kappa,\tau,\eps$.
Let $\mathcal G_d^>$ denote the projection onto the characters of
$U_{N_d}$ with $\cond(\psi^3)>X^\xi$. For some fixed $c>0$ we have
\begin{equation}\label{eq:CU3}
       \frac1N\sum_{d\in\Z\setminus\{0\}}\|\mathcal G_d^>\|_{L^2(U_{N_d})}^2\ll P^5 X^{-c}.
\end{equation}
Indeed, the Fourier multiplier in \eqref{eq:CU2} is the product of
$\frac1K\sum_{\ell\sim K}\beta_\ell\psi^3(\ell)$ and
$\frac1K\sum_{r\sim K}\beta'_r\bar\psi^3(r)$, since $N_d$ and $d$
have the same prime divisors. By Parseval's identity and
$\|G_d\|_\infty\le1$, the squared norm is
\[
 \ll\max_{\substack{\psi\bmod N_d\\\cond(\psi^3)>X^\xi}}
       \biggl|\frac1K\sum_{\ell\sim K}\beta_\ell\psi^3(\ell)\biggr|^2 .
\]
For fixed $W_0$ the map
$|d|\mapsto N_d$ is injective, since the extra factor in
\eqref{eq:Nd} is determined by the prime divisors of $N_d$.
We may therefore extend the nonnegative sum to all moduli in
dyadic intervals meeting $N/P^2\le N_d\ll NP^5$ and apply
\eqref{eq:max} with lower exponent $\min(b_*/2,\lambda)=\lambda$
and upper exponent $3$ for the lengths. Choosing an integer $j$
with $j\lambda>8$, we obtain \eqref{eq:CU3} with right side
$O(P^5 X^{-\xi/j+o(1)})$, since $N_d\ll NP^5$.
Thus we may take $c=\xi/(2j)$.

For fixed $d$ the multiplicity of each
$x=ua/(vb)\bmod N_d$ with $(a,b)=1$ is, by \eqref{eq:ratio},
\[
          \ll 1+A_1A_2/N_d\ll A_1A_2/N_d ,
\]
since $A_1A_2/N_d\gg X^{b_*-3\lambda}P^{-11}$ and $\tau$ is small.
Consequently
\[
 \frac1{A_1A_2}\sum_{\substack{a\sim A_1,\ b\sim A_2\\
                       (a,b)=(ab,d)=1}}
        |\mathcal G_d^>(ua/(vb))|^2
             \ll \|\mathcal G_d^>\|_{L^2(U_{N_d})}^2 .
\]
We apply Cauchy's inequality first to the sum over pairs and then
to the sum over $d$. Since $\#\{d\}/N\ll P^2$, \eqref{eq:CU3}
bounds this contribution to $\mathcal M$ by
$O(P^{7/2}X^{4\kappa-c/2+o(1)})$, including the sum over the
characters of small conductor.

By \eqref{eq:cubecount}, at most $X^{\xi+o(1)}$ characters $\psi$
remain for each $d$, all with coefficients $O(1)$.
For fixed $d,\psi$ we separate the variables by writing
$\psi(ua/(vb))=\psi(u/v)\psi(a)\overline{\psi(b)}$.
It therefore suffices to estimate sums of the form
\begin{equation}\label{eq:CU4}
 \begin{aligned}
 \frac1{A_1A_2}
 \sum_{\substack{a\sim A_1,\ b\sim A_2\\(a,b)=1}}
 \ \sum_{\substack{t\mid a,\ w\mid b\\t,w\ge X^{\kappa_0/2}\\
                   t,w\ {\rm squarefree}\\p\mid tw\Rightarrow p\equiv1\bmod3}}
 &\ \sideset{}{^*}\sum_{\substack{\theta_t\bmod t,\ \theta_w\bmod w\\
                                 \theta_t^3=\theta_w^3=1}}
     A'(a,\theta_t)B'(b,\theta_w)
     \overline{\theta_t(b)}\theta_w(a),
 \end{aligned}
\end{equation}
where the star restricts both characters to be primitive and the
coefficients are bounded by a constant.
We divide the conductors into dyadic intervals $t\sim T_1,w\sim T_2$
and fix $a_0=a/t,b_0=b/w$. The coprimality condition becomes
\[
 (a_0,b_0)=1,\quad (t,b_0)=(w,a_0)=1,\quad(t,w)=1 .
\]
The first condition involves only the fixed integers, the next two
apply separately to the two conductors, and the last is imposed by
the matrix in Lemma~\ref{l:cubic}. We absorb
$\overline{\theta_t(b_0)},\theta_w(a_0)$ into the respective
coefficients. At each conductor we number the primitive cubic
characters and fix an index on each side, taking the coefficient
to be zero if there is no character with that index. There are at
most $X^{o(1)}$ pairs of indices.

By \eqref{eq:cubic} and the counting norms of the coefficients,
the unnormalized sum for fixed $a_0,b_0$ and indices is
\[
 \ll X^{o(1)} T_1T_2
        \big(T_1^{-1/2}+T_2^{-1/2}+(T_1T_2)^{-1/6}\big)
       \ll X^{-\kappa_0/6+o(1)}T_1T_2 .
\]
There are $O(A_1 A_2/(T_1T_2))$ choices of $a_0,b_0$.
Summing over these choices and the dyadic intervals gives the same
power saving in \eqref{eq:CU4}. Combining the estimates, we obtain
\begin{equation}\label{eq:CU6}
 \frac1N\sum_{d\in\Z\setminus\{0\}}|S_d|
  \ll P^5 X^{4\kappa+o(1)}
         \left(K^{-1}+A^{-1}+X^{-c/2}+X^{\xi-\kappa_0/6}\right).
\end{equation}
The factor $P^5$ accounts for both the error from $r\mid a$ or
$\ell\mid b$ after summation over $d$ and the factor $P^{7/2}$
from \eqref{eq:CU3}. For $0<\kappa<\min(\lambda,c,\kappa_0)/200$
we thus have $\mathcal M\ll P^5 X^{-c_*+o(1)}$, where
\[
   c_*=\min(\lambda,b_*,c/2,\kappa_0/6-\xi)-4\kappa>0 .
\]
This proves \eqref{eq:Sgoal} in case \textup{(ii)}.

\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:ge}]
In case \textup{(i)}, take $c_*$ from Lemma~\ref{l:det-small-fourier}
and choose $\tau$ sufficiently small for that lemma, with
\[
  0<\tau<\frac{\min(c_*,\lambda,b_*,\sigma)}{1000}.
\]
In case \textup{(ii)}, make the same choice with $\kappa_0$
in place of $\sigma$ and $c_*$ from Lemma~\ref{l:det-cubic}.
Set $\eps_0=\tau/100$.
These choices meet the preceding requirements. In particular,
$2\tau+\kappa<\kappa_0/2$ in case \textup{(ii)}, as required in
\eqref{eq:CU1}. For $0<\eps\le\eps_0$, the contribution of the
exceptional sets in \eqref{eq:GE5error} is $O(X^{-0.92\tau})$.
The other two terms in \eqref{eq:det-reduction} are
$\ll X^{o(1)}(P^{93}X^{-c_*}+P^{85}/K)$.
Consequently \eqref{eq:GE4} holds with $\delta'=\tau/2$.
Multiplying by $X^{2\eps}$ and taking the square root proves
\eqref{eq:GE3} with $\delta_0=\tau/5$.
\end{proof}

\section{Proof of Proposition~\ref{p:main}}\label{s:bilinearproof}

We complete the proof of Proposition~\ref{p:main} by estimating the
three weighted sums in Proposition~\ref{p:bilinear-reduction}.
The two sums with large character conductor are handled using
Proposition~\ref{p:ge}. For the remaining sum, we reduce to cubic
characters and treat intermediate and logarithmic conductors separately.

\subsection{Large conductors.}\label{s:BAapplication}

Choose $\kappa>0$ admissible in Proposition~\ref{p:ge}\textup{(ii)}
with $b_*=\delta$, $\lambda=\delta/100$ and $\kappa_0/2$ as the
exponent in the lower bound for the conductor.
For an integer $j_*$ with $j_*\delta/4>8$, let
\[
      \sigma'=\tfrac12\min(\delta,\kappa/j_*).
\]
\begin{lemma}\label{l:fourier-average}
For fixed $J_1,J_2>0$ and the sampling parameters of Subsection~\ref{ss:sampling},
we have, uniformly in the Fourier mode,
\begin{equation}\label{eq:BA13}
 \frac1A\sum_{n\in\Z\setminus\{0\}}
     \max_{\substack{\psi\bmod |n|\\\cond(\psi^3)>X^\kappa}}
             |\widehat f_n(\psi)|^2\ll X^{-\sigma'}.
\end{equation}
The exponent $\sigma'$ is independent of $h,J_1,J_2$; the implied
constant and the lower bound on $X$ may depend on them.
\end{lemma}

\begin{proof}
We expand $\ind_{(m_1,m_2)=1}$ in \eqref{eq:BA11} by M\"obius inversion,
with $j$ running over the common divisors. For $j>\sqrt U$ the number of
pairs of multiples is $O((U/(h_1j))^2)$, so the tail is
$\ll X^{o(1)}/\sqrt U$ for each $n$. For $j\le\sqrt U$ we fix
$h_1,d,j$. The summand vanishes if $(j,q)>1$. When $(j,q)=1$, let
$Y=U/(h_1j)$. We have
\[
  \frac{|n|Y^2}{U^2\varphi(q)}
   =\frac q{\varphi(q)}\frac{d}{h_1^2j^2}
   \ll X^{o(1)}j^{-2},
\]
since $d\le h_1^3$ and $h_1\le (\log X)^{J_1}$. The trivial bound
for the second sum therefore gives a contribution
\[
 \ll X^{o(1)}j^{-2}
       \biggl|\frac1Y\sum_{y\in\Z_{\ge1}} \vartheta_1(h_1jy)\bar\psi^3(y)\biggr|.
\]
Here $Y\ge X^{\delta/3}$ for large $X$. With $d$ fixed and
$q=|n|/d$, the coefficients are independent of $q$, and the
conductor of $\psi^3$ is unchanged on passage to this modulus. We divide
the range of $q$ between $A/(\log X)^{O(1)}$ and $O(A)$ into dyadic
intervals and apply \eqref{eq:max} with lower and upper exponents
$\delta/4$ and $3$, respectively. The range $y\asymp Y$ is covered
by a bounded number of dyadic intervals, on each of which we take
the coefficients to be zero outside the given range. Write
\[
 M_{h_1,j}(q)=
 \max_{\substack{\chi\bmod q\\\cond(\chi)>X^\kappa}}
 \biggl|\frac1Y\sum_{y\in\Z_{\ge1}}\vartheta_1(h_1jy)\chi(y)\biggr|.
\]
For fixed $d\mid h_1^3$, each $q$ corresponds to at most two values
$n=\pm dq$. Hence, for $n$ in the common range,
\[
 \begin{aligned}
 &\frac1A
 \sum_{\substack{n\in\Z,\ d\mid n\\
 A(\log X)^{-J_2}/C_1\le |n|\le C_1A}}
       M_{h_1,j}(|n|/d)^2\\
 &\quad\ll
 \sum_{\substack{Q=2^k,\ k\in\Z\\
 Q\le C_1A/d,\ 2Q>A/(C_1d(\log X)^{J_2})}}
       \frac QA X^{-\kappa/j_*+o(1)}
 \ll X^{-\kappa/j_*+o(1)} .
 \end{aligned}
\]
The bound $|\vartheta_i|\le (\log X)^{O(h)}$ contributes a factor $X^{o(1)}$.
By the triangle inequality for the normalized $\ell^2$ norm in $n$,
the square root of the left side of \eqref{eq:BA13} is
\[
 \ll X^{o(1)}
   \Bigl(U^{-1/2}+\sum_{1\le h_1\le (\log X)^{J_1}}\sum_{d\mid h_1^3}
             \sum_{1\le j\le\sqrt U} j^{-2}X^{-\kappa/(2j_*)}\Bigr).
\]
This proves \eqref{eq:BA13} with the choice of $\sigma'$ made above.
\end{proof}

Take $\sigma=\sigma'/2$ in Proposition~\ref{p:ge}\textup{(i)}, and
choose common admissible exponents $\eps_0,\delta_0$ for
this case and case \textup{(ii)} with the parameters specified above.
These exponents are independent of $h$. We can therefore fix the
sampling parameters by taking
\begin{equation}\label{eq:params}
 0<\rho<\min(\eps_0,\delta_0,\delta)/20,\qquad
 0<\gamma_0<\rho/20,\qquad 0<\omega<\gamma_0/10 .
\end{equation}
This choice satisfies the preliminary conditions in
Subsection~\ref{ss:sampling}; choose $h$ and $\nu$ as constructed there.

\begin{lemma}\label{l:large-conductors}
With these parameters, for $i\in\{1,2\}$ we have
\begin{equation}\label{eq:high-conductors}
 \sum_{\nu'\in\Z^8}|\lambda_{\nu'}|
       |\mathcal B_{\nu'}(f^{(i)})|
       \ll X^{-9\rho/5+o(1)}.
\end{equation}
\end{lemma}

\begin{proof}
We first estimate the contribution from $P_2(n)>X^{\eps_0/2}$. The number of squarefull integers up to
$Y$ is $O(\sqrt Y)$, since each is of the form $a^2b^3$. Summing over
dyadic intervals, we find that the sum of their reciprocals beyond
$H$ is $O(H^{-1/2})$. Thus at most $O(A X^{-\eps_0/4})$ values of
$n$ are excluded. Each nonzero determinant $\Delta$ occurs for
$O(D)$ pairs of vectors. Indeed, for a fixed primitive $z_1$ the
possible $z_2$ lie on a line with spacing $|z_1|\asymp\sqrt D$.
By \eqref{eq:BA10}, after multiplication by $g^3/D^2$ the excluded
terms contribute $O(X^{\gamma-\eps_0/4+o(1)})$.

For fixed $c$ we group the vectors by their common direction
modulo $c^3$. Consider the classes whose lattices have a nonzero
vector of length $<c^{3/2}X^{-\rho}$. There are $O(c^3X^{-2\rho})$
such classes by \eqref{eq:V}, each with $O(D/c^3)$ choices for $z_1$.
Once $z_1,g$ are fixed, the second vector must have the same
direction as the first modulo $g^3$, leaving $O(D/g^3)$ choices. We may therefore
omit these classes at a total cost of $O(X^{\gamma-2\rho+o(1)})$.

In each remaining lattice let $P$ be the matrix of a positively
oriented reduced basis. Its columns have length $\ll c^{3/2}X^\rho$
and $\|P^{-1}\|\ll c^{-3/2}X^\rho$. Writing $z_i=P z_i'$, we see
that the $z_i'$ are primitive and satisfy
\begin{equation}\label{eq:BA14}
 \begin{gathered}
 \sqrt N X^{-\rho}\ll|z_i'|\ll\sqrt N X^\rho,\qquad
 [z_1',z_2']=\ell^3n,\\
 \rho_{|n|}(z_1,z_2)=\rho_{|n|}(z_1',z_2').
 \end{gathered}
\end{equation}
The last equality holds even when $(c,n)>1$. Indeed, multiplying the
congruence for $z_1',z_2'$ by $P$ gives the same scalar for $z_1,z_2$,
which is unique by primitivity. Conversely, when summing over the new
variables we impose the primitivity of $P z_i'$ separately on each
column. The basis matrix, the two column weights and the functions
of $n$ are all independent of $\ell$.

To apply Proposition~\ref{p:ge}, fix $i\in\{1,2\}$ and one
Fourier mode $\nu'$. Since $\mathcal L_K$ consists of the primes
in $[K,2K)$, we have $8K/\#\mathcal L_K\ll\log X$. Let
\[
 Z_a=\max(1,\sup_{z\in\Z[\ii]}|a_z|).
\]
For each $c$ and each remaining direction $\mathfrak u$, we use the
basis $P=P(c,\mathfrak u)$ and define
\begin{equation}\label{eq:transfer}
 \begin{aligned}
 c_j(z)&=Z_a^{-1}\ind_{Pz\ \prim}a_j(Pz) \quad (j=1,2),\\
 \beta_\ell&=\ell^3 D_{\nu'}(\ell/K)/(8K^3),\\
 f_n^*(s)&=X^{-\gamma-\rho/10}\ind_{P_2(n)\le X^{\eps_0/2}}f_n^{(i)}(s).
 \end{aligned}
\end{equation}
For sufficiently large $X$ all these coefficients are bounded by
one in absolute value, uniformly in the Fourier mode. Denote by
$\mathcal T^*$ the sum \eqref{eq:GE2} with these coefficients.
The contribution of the remaining terms to $\mathcal B_{\nu'}(f^{(i)})$ is
\begin{equation}\label{eq:classidentity}
 \begin{aligned}
 &\frac{8K Z_a^2 X^{\gamma+\rho/10}}{D^2\#\mathcal L_K\prod_{i=1}^{m}\#\mathcal P_i}
 \sum_{\substack{p_i\in\mathcal P_i\ (1\le i\le m)\\
 c=\prod_{i=1}^{m}p_i}}
 c^3 C_{\nu'}(c/C_0)\\
 &\quad\cdot
 \sum_{\substack{\mathfrak u\in\proj_{c^3}\\
 \lambda_{\mathfrak u}\ge c^{3/2}X^{-\rho}}}
 \sum_{\substack{z,w\in\Z[\ii]\\
 (x,y)=(u,v)=1}}
       c_1(z)c_2(w)\mathcal T^*(z,w).
 \end{aligned}
\end{equation}
Indeed, every primitive $Pz$ has the prescribed direction, and the two
indicators of primitivity in \eqref{eq:transfer} select exactly the
original primitive columns. The basis has determinant $c^3$, and
$(8K^3/\#\mathcal L_K)\beta_\ell$ includes the probability of choosing the
prime in question. If several primes are admissible for a given pair,
each is counted on both sides.

We apply Proposition~\ref{p:ge} with the large parameter
$X_*=K^{1/\lambda}$. By \eqref{eq:scales} and \eqref{eq:BA4},
\[
 X\le X_*\le X^{1.1},\qquad X_*^\delta\le A\le X_*,
 \qquad X_*^{\kappa_0/2}\le X^{\kappa_0},\qquad X^\kappa\le X_*^\kappa .
\]
With $\eps=\eps_0$, the common range of $n$, the restriction on its
squarefull part and \eqref{eq:BA14} give the required support conditions
for $X_*$. For $i=1$, \eqref{eq:BA13} bounds the sum of the squared
maxima by $O(A X^{-\sigma'})=o(A X_*^{-\sigma'/2})$. For $i=2$ the
two inequalities for the conductors give hypothesis \textup{(ii)}.
It follows that the inner sum in \eqref{eq:classidentity} is
$\ll N^2 X^{-\delta_0}$ for each class. There are $O_h(c^3)$
classes, since $c$ has at most $h$ prime factors. As
$c^6N^2/D^2=(c/C_0)^6\ll_h1$, summing over the classes and adding
the two error terms above gives
\begin{equation}\label{eq:allhigh}
 |\mathcal B_{\nu'}(f^{(i)})|
 \ll X^{\gamma+\rho/10+o(1)}
       (X^{-\eps_0/4}+X^{-2\rho}+X^{-\delta_0}).
\end{equation}
By \eqref{eq:params}, $\gamma+\rho/10<\rho/5$ and
$\min(\eps_0/4,2\rho,\delta_0)=2\rho$.
Combining \eqref{eq:allhigh} with
$\sum_{\nu'\in\Z^8}|\lambda_{\nu'}|\ll(\log X)^{O(1)}$
proves \eqref{eq:high-conductors}.
\end{proof}

\subsection{Reduction to cubic characters.}\label{s:low}

Define
\[
 \Psi(\widetilde z_1,\widetilde z_2)
 =\frac{\Xi(v_0)}{\zeta(2)|v_0|}
   \iint_{(0,\infty)^2}\Phi(\widetilde z_1,\widetilde z_2;s_1,s_2)\dd s_1\dd s_2 .
\]
We take $\Psi=0$ near $v_0=0$ and include fixed outer cutoffs on
the two annuli. The function $\Psi$ is independent of $g$, and
each of its derivatives of fixed order is bounded by a power of $\log X$.

\begin{lemma}\label{l:cubic-reduction}
For fixed $J_1,J_2>0$, the weighted sum
$\sum_{\nu'\in\Z^8}\lambda_{\nu'}\mathcal B_{\nu'}(f^{(0)})$
equals the following expression up to an error $O(X^{-c})$ for
some fixed $c>0$:
\begin{equation}\label{eq:LS2}
 \begin{aligned}
 &\frac1{D^2\#\mathcal L_K\prod_{i=1}^{m}\#\mathcal P_i}
 \sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le m)\\
 g=\ell\prod_{i=1}^{m}p_i}}g^3
 \sum_{\substack{z_1,z_2\in\Z[\ii],\ n\in\Z\setminus\{0\}\\
 (x_1,y_1)=(x_2,y_2)=1\\
 [z_1,z_2]=g^3n}}
 a_{z_1}\bar a_{z_2}\Psi(\widetilde z_1,\widetilde z_2)\\
 &\quad\cdot\sum_{1\le h_1\le(\log X)^{J_1}}\frac{d}{h_1^2}
 \prod_{p\mid q}\frac p{p+1}
 \sum_{\substack{r\mid q\\r\le X^{\kappa_0}}}
       \ \sideset{}{^*}\sum_{\substack{\theta\bmod r\\\theta^3=1}}
                               \theta(\rho_r(z_1,z_2)).
 \end{aligned}
\end{equation}
Here $d=(h_1^3,n)$ and $q=|n|/d$. The starred sum includes the
trivial character when $r=1$.
\end{lemma}

\begin{proof}
We first recover the smooth weight in the weighted sum.
For fixed $z_1,z_2,c,\ell$ with $\Delta=g^3n\ne0$ and an independent
variable $s\in U_{|n|}$, let
\[
 \mathcal H_n(s)=\frac{A_g}{U_g^2}\Xi(v_0)
   \sum_{\substack{t_1,t_2\in\Z_{\ge1}\\(t_1,t_2)\le (\log X)^{J_1}}}
      \vartheta(t_1)\vartheta(t_2)\Phi(\widetilde z_1,\widetilde z_2;gt_1/X^{1/6},gt_2/X^{1/6})
      \ind_{t_1^3\equiv s t_2^3\bmod |n|}.
\]
Let $P_{n,0}$ denote the projection onto the characters in row $0$
of \eqref{eq:BA12}. Writing the frequency subscript explicitly, we have
\[
 P_{n,0}\mathcal H_n(s)=
 \sum_{\nu'\in\Z^8}\lambda_{\nu'} L_{1,\nu'}(\widetilde z_1)L_{2,\nu'}(\widetilde z_2)
 C_{\nu'}(c/C_0)D_{\nu'}(\ell/K) f_{n,\nu'}^{(0)}(s).
\]
The projection is a finite sum and the Fourier series converges
absolutely, so we may interchange the two sums. The restriction on
$n$ is now redundant, since it follows from the support of
$\Xi(v_0)\Phi$. We evaluate the identity at $s=\rho_{|n|}(z_1,z_2)$,
with no restriction on the squarefull part or on the direction
modulo $c^3$.

For a character $\theta$ in this projection, write
\[
 h_1=(t_1,t_2)\le(\log X)^{J_1},\qquad
 d=(h_1^3,n),\qquad q=|n|/d,\qquad r=\cond(\theta).
\]
Only the terms with $r\mid q$ contribute, by \eqref{eq:BA11}.
Let $v_1,v_2$ be independent products sampled from
$\mathcal P_{m+1},\ldots,\mathcal P_h$, as in \eqref{eq:split}.
All their prime factors exceed $(\log X)^{J_1}$,
so on expanding $\vartheta(t_1)\vartheta(t_2)$ we may write
\[
 t_i=h_1v_i j_i,\qquad Y_i=\frac{X^{1/6}}{g h_1 v_i},
 \qquad s_i=j_i/Y_i,\qquad j_i\asymp Y_i.
\]
By \eqref{eq:split} each $g v_i$ is a product of the prescribed primes,
so $g v_i\asymp_h S$. Let $R=X^{1/6}/S$. It follows from
\eqref{eq:scales} and the bound on $h_1$ that
\[
 X^{\delta/8}\le R\le X^{\delta/6},\qquad
 Y_i\asymp_h R/h_1\gg R(\log X)^{-J_1}.
\]
Since $v_1v_2Y_1Y_2=U_g^2/h_1^2$, the Fourier coefficient for
fixed $h_1,\theta$, including the factor $A_g/U_g^2$, is
\begin{equation}\label{eq:lowcoeff}
 \begin{aligned}
 &\frac{A_g}{\varphi(q)h_1^2
       \bigl(\prod_{k=m+1}^{h}\#\mathcal P_k\bigr)^2}
 \sum_{\substack{p_{1,k},p_{2,k}\in\mathcal P_k\ (m<k\le h)\\
 v_i=\prod_{k=m+1}^{h}p_{i,k}\ (i=1,2)}}
 \frac1{Y_1Y_2}\\
 &\quad\cdot
 \sum_{\substack{j_1,j_2\in\Z_{\ge1}\\
 (v_1j_1,v_2j_2)=(v_1v_2j_1j_2,q)=1}}
 \Xi(v_0)\Phi(\widetilde z_1,\widetilde z_2;j_1/Y_1,j_2/Y_2)\,
       \bar\theta^3(v_1j_1)\theta^3(v_2j_2).
 \end{aligned}
\end{equation}
The coprimality conditions in this sum allow us to use the primitive
representative of $\theta$ modulo $r$. Fourier inversion multiplies
\eqref{eq:lowcoeff} by $\theta(\rho_r(z_1,z_2))$.

Suppose first that $\theta^3$ is nonprincipal. With all variables
except $j_1$ fixed, we expand the coprimality conditions on this
variable into at most $X^{o(1)}$ divisor sums. On multiples of an
integer coprime to $r$, the character sum over a complete period
modulo $r$ vanishes, even if the cube is imprimitive. On multiples
of any other integer the character vanishes identically. Partial
summation against the smooth weight thus gives, after division by
$Y_1$, the bound $\ll X^{\kappa_0+o(1)}/R$. There are at most
$X^{\kappa_0+o(1)}$ characters for each $n$, since $r\mid q$.
Moreover, $A_g/(\varphi(q)h_1^2)\ll (\log X)^{O(1)}$ by
$|n|\gg A (\log X)^{-J_2}$ and $q/\varphi(q)\ll\log(2q)$. For every $g$,
\begin{equation}\label{eq:LS1}
 \frac{g^3}{D^2}
 \sum_{\substack{z_1,z_2\in\Z[\ii]\\
 |z_1|^2,|z_2|^2\asymp D\\
 (x_1,y_1)=(x_2,y_2)=1\\
 g^3\mid[z_1,z_2]}}1\ll1
\end{equation}
by \eqref{eq:V}, where the size conditions specify the same fixed
support annuli as above. The total contribution from characters whose cubes are
nonprincipal is therefore $\ll X^{2\kappa_0+o(1)}/R$. This gives
a power saving since $R\ge X^{\delta/8}$ and $2\kappa_0<\delta/8$.

Suppose now that $\theta^3=1$ on $U_r$, including the case $r=1$.
The character factors in \eqref{eq:lowcoeff} are then identically one
on the range of summation, and it remains to determine the density
of the coprimality conditions.

The probability that $(v_1,v_2)>1$ or $(v_1v_2,q)>1$ is
$\ll X^{-\omega+o(1)}$, since each prime set has $\gg X^\omega/\log X$
elements and $q$ has only $O_\omega(1)$ prime factors of this size
or larger. Counting positive multiples of these primes, we see that
omitting the conditions $(j_1,v_2)=(j_2,v_1)=1$ introduces an error
of $O(X^{-\omega+o(1)})$ in the normalized sum. Both estimates are
uniform in $g,n$ because the two products $v_i$ are chosen
independently of $g$.

The density for $(j_1,j_2)=1$ and $(j_1j_2,q)=1$ is
\begin{equation}\label{eq:denslow}
 \prod_{p\nmid q}(1-p^{-2})\prod_{p\mid q}(1-p^{-1})^2
         =\frac1{\zeta(2)}\prod_{p\mid q}\frac{p-1}{p+1}.
\end{equation}
For a uniform estimate of the error we use M\"obius inversion and
truncate the sum over the common divisor $l$ at $R^{1/4}$.
The normalized tail is
$\ll (\log X)^{O(1)}\sum_{\substack{l\in\Z\\l>R^{1/4}}}l^{-2}$, since the $j_i$
are positive and lie in bounded intervals after rescaling.
When $(l,q)=1$ we expand the two remaining coprimality conditions
as sums over divisors of $q$. For each choice of divisors, bounded
variation on the rescaled intervals gives a normalized error of
$O((\log X)^{O(1)}(Y_1^{-1}+Y_2^{-1}))$ in replacing the two
one-dimensional Riemann sums by integrals. We may sum these errors
with a power saving, since
$\tau(q)^2 R^{1/4}(Y_1^{-1}+Y_2^{-1})\ll R^{-3/4}X^{o(1)}$.
Extending the sum over $l$ to infinity gives the product
in \eqref{eq:denslow}. There are at most $X^{o(1)}$ characters of
order dividing three on each $U_{|n|}$, so \eqref{eq:LS1} gives the
same saving after summation over all pairs.

We simplify the arithmetic factor using
\[
 \frac1{\varphi(q)}\prod_{p\mid q}\frac{p-1}{p+1}
          =\frac1q\prod_{p\mid q}\frac p{p+1},
 \qquad \frac{A_g}{q}=\frac d{|v_0|}.
\]
Substituting these identities into \eqref{eq:lowcoeff} gives
\eqref{eq:LS2}. The change of variables $s_i=j_i/Y_i$ removes $g$
from the integrand, while $A_g/q=d/|v_0|$ separates the arithmetic
factor $d$ from the smooth factor $1/|v_0|$.
The errors above are
$O\bigl(X^{o(1)}(X^{2\kappa_0}/R+X^{-\omega}+R^{-1/4})\bigr)$.
Since $R\ge X^{\delta/8}$ and $\kappa_0=\delta/1000$, this is
$O(X^{-c})$ for some fixed $c>0$.
\end{proof}

To estimate \eqref{eq:LS2}, we expand its arithmetic factor.
For each $h_1$ we sum over $d\mid h_1^3$ using the identities
\begin{align*}
 \ind_{d=(h_1^3,n)}
    &=\ind_{d\mid n}\sum_{\substack{k\mid h_1^3/d\\k\mid n/d}}\mu(k),\\
 \prod_{p\mid q}\frac p{p+1}
    &=\sum_{j\mid q}\lambda_j,\qquad
                         \lambda_j=\frac{\mu(j)}{\prod_{p\mid j}(p+1)} .
\end{align*}
We truncate the sum over $j$ at $X^{\kappa_0}$. Since $|\lambda_j|\le1/j$,
the tail contributes $\ll X^{-\kappa_0+o(1)}$ for each pair, even
after summation over the divisors and characters. By \eqref{eq:LS1}
the same bound holds for the normalized sum over all pairs.
The remaining arithmetic kernels have the form
\begin{equation}\label{eq:LS3}
          \ind_{g^3 f_r\mid\Delta}\,\theta(\rho_r(z_1,z_2)),
           \qquad f_r=d\,\lcm(k,j,r)\le X^{2\kappa_0+o(1)} .
\end{equation}
We interpret the kernel as zero if the divisibility condition fails.
Indeed, the conditions $g^3\mid\Delta$, $d\mid n$ and $k,j,r\mid n/d$,
with $n=\Delta/g^3$, are together equivalent to $g^3f_r\mid\Delta$,
even when $(g,f_r)>1$. The corresponding coefficient is
$(d/h_1^2)\mu(k)\lambda_j$, and $f_r\le h_1^3jr$.
The terms with $\Delta=0$ have weight zero. They are included
before each Fourier expansion of $\Psi$, since the individual
Fourier terms need not vanish on the diagonal.

For each fixed $C>0$, we have
\begin{equation}\label{eq:LS4}
 \frac{g^3}{D^2}
 \sum_{\substack{z_1,z_2\in\Z[\ii],\ n\in\Z\setminus\{0\}\\
 |z_1|^2,|z_2|^2\asymp D\\
 (x_1,y_1)=(x_2,y_2)=1\\
 [z_1,z_2]=g^3n}}
 \tau(|n|)^C\ll_C (\log X)^{O_C(1)} .
\end{equation}
Indeed, each $n\ne0$ occurs for $O(D)$ pairs, and $|n|\ll D/g^3$.
For $Z\ge2$ we have
\[
 \frac1Z\sum_{1\le n\le Z}\tau(n)^C
   \le \prod_{p\le Z}\left(1+\frac{2^C}{p}+O_C(p^{-2})\right)
   \ll_C(\log Z)^{2^C}
\]
by replacing $1/Z$ with $1/n$ and applying Mertens' theorem.
Taking $Z$ to be a sufficiently large multiple of $D/g^3$ proves
\eqref{eq:LS4}.

\subsection{Intermediate conductors.}\label{ss:intermediate-conductors}

\begin{lemma}\label{l:intermediate-conductors}
Fix $J_1,J_2>0$. For every $H'>0$, one can choose a fixed $J_4>0$
such that the portion of \eqref{eq:LS2} with
\[
             (\log X)^{J_4}<r\le X^{\kappa_0}
\]
is $O_{H'}((\log X)^{-H'})$.
\end{lemma}

\begin{proof}
For fixed $g$ we group pairs of vectors by their common direction
modulo $g^3$. We omit the classes whose lattices have a nonzero vector
of length $<g^{3/2}(\log X)^{-J_3}$. The number of pairs in these
classes, multiplied by $g^3/D^2$, is $O((\log X)^{-2J_3})$ by
\eqref{eq:V}. Before expanding $\Psi$, the sum of the absolute values
of the coefficients for each pair off the diagonal is at most
$(\log X)^{O(1)}\tau(|n|)^C$ for some fixed $C$. This bound includes
the sums over divisors and holds for any restriction on the conductor.
The diagonal has weight zero. By \eqref{eq:LS4} and Cauchy's inequality,
we can therefore save any prescribed power of the logarithm on the
omitted classes by taking $J_3$ sufficiently large, independently of $J_4$.

In each remaining class we choose a positively oriented reduced basis
$P$ and write $z_i=P z_i'$. Then the vectors $z_i'$ are primitive,
$|z_i'|\ll\sqrt A (\log X)^{J_3}$ and $[z_1',z_2']=n$. The scalar
relating the two vectors modulo $r$ is unchanged, as in
\eqref{eq:BA14}, whenever $r\mid n$. In particular,
$g^3 f_r\mid\Delta$ is equivalent to $f_r\mid[z_1',z_2']$.
All conditions on $P z_i'$, including primitivity, can be incorporated
in the corresponding column weight.

Fix $h_1,d,k,j$. For each primitive cubic character $\theta$ of
conductor $r$, we equip $(\Z/f_r\Z)^2$ with normalized counting
measure and denote by $V_\theta$ the space of functions satisfying
\[
 H(w)=0\ \text{on nonprimitive classes},\qquad
 H(sw)=\theta(s)H(w)\quad(s\in U_{f_r}).
\]
Let $\Pi_\theta$ be the orthogonal projection onto $V_\theta$.
In terms of its kernel with respect to this measure, we have for
primitive classes
\begin{equation}\label{eq:LS5}
 \ind_{f_r\mid[z,w]}\theta(\rho_r(z,w))
             =\frac{\varphi(f_r)}{f_r^2}\Pi_\theta(z,w).
\end{equation}
Both sides are defined to be zero if either class is nonprimitive.
For a primitive class $z$ we have
\[
  (\Pi_\theta H)(z)=\frac1{\varphi(f_r)}
          \sum_{s\in U_{f_r}}\overline{\theta(s)}\,H(sz).
\]
Indeed, on each orbit of $\varphi(f_r)$ points this is an orthogonal
projection of rank one. For $w=sz$ we have $\rho_r(z,w)=s^{-1}\bmod r$,
which gives the phase in \eqref{eq:LS5}.

Let $\mathcal Q$ be a square of lattice points of side
$Y\asymp\sqrt A (\log X)^{J_3}$ containing all the $z_i'$, with
normalized counting measure. Let $J_\theta:V_\theta\to L^2(\mathcal Q)$
denote the pullback under reduction to the residue classes above.
We impose no primitivity condition on the points of $\mathcal Q$. Then
\begin{equation}\label{eq:LS6}
 \Bigl\|
 \sum_{1\le r\le X^{\kappa_0}}
 \sideset{}{^*}\sum_{\substack{\theta\bmod r\\\theta^3=1}}
 J_\theta H_\theta\Bigr\|_2^2
 \ll
 \sum_{1\le r\le X^{\kappa_0}}
 \sideset{}{^*}\sum_{\substack{\theta\bmod r\\\theta^3=1}}
 \|H_\theta\|_2^2 ,
\end{equation}
where the sum runs over all primitive characters of order dividing
three and conductor $r\le X^{\kappa_0}$, each counted once.

To prove this, let $m=\lcm(f_r,f_{r'})$. Over the complete set of
vector classes modulo $m$, the pullbacks for distinct characters
are orthogonal. Indeed, their lifts to $U_m$ are distinct by
uniqueness of the inducing primitive character. Multiplying both
coordinates by a unit on which the lifts differ preserves the
uniform measure and hence forces the inner product to vanish.
The pullback also preserves each norm.

In the square, each residue class in either coordinate has
$Y/m+O(1)$ representatives. Thus the relative error in the number
of representatives of each vector class is $O(m/Y)$, and the
resulting error in the inner product is
\[
      O(m/Y)\|H_\theta\|_2\|H_{\theta'}\|_2 .
\]
Here $m\le X^{4\kappa_0+o(1)}$ and $Y\gg X^\delta$, while the local
count gives at most $X^{\kappa_0+o(1)}$ cubic characters. Since
$5\kappa_0<\delta$, the errors sum to
\[
 o(1)\sum_{1\le r\le X^{\kappa_0}}
 \sideset{}{^*}\sum_{\substack{\theta\bmod r\\\theta^3=1}}
 \|H_\theta\|_2^2,
\]
proving \eqref{eq:LS6}.

For each Fourier term of $\Psi$ we extend the two column weights by
zero to the inadmissible points of $\mathcal Q$. The pullback of
the kernel $\Pi_\theta$ to the square is the kernel of
$J_\theta J_\theta^*$, as one sees by expanding in an orthonormal
basis of $V_\theta$. When $r>(\log X)^{J_4}$, the factor in
\eqref{eq:LS5} is bounded by $1/r\le (\log X)^{-J_4}$. Thus
\eqref{eq:LS6} gives by duality, for any two functions $b_1,b_2$
on the square,
\[
 \biggl|
 \sum_{(\log X)^{J_4}<r\le X^{\kappa_0}}
 \sideset{}{^*}\sum_{\substack{\theta\bmod r\\\theta^3=1}}
 \frac{\varphi(f_r)}{f_r^2}
       \langle J_\theta^* b_1,J_\theta^* b_2\rangle\biggr|
            \ll (\log X)^{-J_4}\|b_1\|_2\|b_2\|_2 .
\]
With the normalized inner products
\[
\begin{aligned}
 \langle f,h\rangle&=\frac1{f_r^2}
       \sum_{w\in(\Z/f_r\Z)^2}f(w)\overline{h(w)},\\
 \langle f,h\rangle&=\frac1{|\mathcal Q|}
       \sum_{w\in\mathcal Q}f(w)\overline{h(w)}
\end{aligned}
\]
on the residue classes and the square, respectively, we have
\[
 \langle J_\theta^* b_1,J_\theta^* b_2\rangle
 =\frac{1}{|\mathcal Q|^2}\sum_{z,w\in\mathcal Q}
  \Pi_\theta(z\bmod f_r,w\bmod f_r)b_1(w)\overline{b_2(z)} .
\]
Applying this identity to the two complex column weights, we obtain
for the unnormalized sum in each class in this range
\begin{equation}\label{eq:LS7}
       \ll|\mathcal Q|^2 (\log X)^{O(1)-J_4}
                \ll A^2 (\log X)^{4J_3+O(1)-J_4}.
\end{equation}
Summing \eqref{eq:LS7} over the $O(g^3)$ classes and multiplying
by $g^3/D^2$ introduces no further loss, since $g^6 A^2\asymp D^2$.
Summation over $h_1,d,k$ with weight $d/h_1^2$ costs at most a
fixed power of the logarithm, as do
$\sum_{1\le j\le X^{\kappa_0}}|\lambda_j|$ and the sum of the absolute
values of the Fourier coefficients of $\Psi$. These powers of
$\log X$ are independent of $J_4$. We therefore obtain the desired
saving by choosing $J_4$ sufficiently large in terms of $H',J_1,J_2,J_3$.
\end{proof}

\subsection{Logarithmic conductors.}\label{ss:logconductors}

\begin{lemma}\label{l:logarithmic-conductors}
Assume \eqref{eq:SW}. For fixed $J_1,J_2,J_4>0$ and every $H'>0$,
the portion of \eqref{eq:LS2} with $r\le(\log X)^{J_4}$, including
$r=1$, is $O_{H'}((\log X)^{-H'})$.
\end{lemma}

\begin{proof}
For $r\le (\log X)^{J_4}$ we retain all directions modulo $g^3$.
Still excluding the diagonal, we truncate the sum over $j$ at
$(\log X)^{J_5}$. By \eqref{eq:LS4} the tail contributes
$O((\log X)^{O(1)-J_5})$, since the number of admissible $j$ is at most
$\tau(|n|)$ and $|\lambda_j|\le1/j$. We choose $J_5$
large enough to make this error $O((\log X)^{-H'})$. Then $f_r\le h_1^3jr\le (\log X)^{3J_1+J_5+J_4}$,
so $(f_r,g)=1$ for large $X$.

We can now include the diagonal, which has weight zero. We expand
$\Psi$ in a Fourier series in the four coordinates of $\widetilde z_1,\widetilde z_2$,
keeping only the terms with $\|\xi\|_\infty\le (\log X)^{J_6}$.
By integration by parts the error is uniformly smaller than any
prescribed negative power of $\log X$ if $J_6$ is sufficiently large.
Both the number and the size of the arithmetic weights are bounded
by powers of $\log X$ independent of $J_6$, and \eqref{eq:LS1}
applies to the enlarged sum.

We sort $z_1,z_2$ separately into residue classes modulo $f_r$.
Since $(f_r,g)=1$, the condition in \eqref{eq:LS3} is equivalent to
$f_r\mid\Delta$ and $g^3\mid\Delta$. The two classes determine
whether the first condition holds and, if so, the value of the phase.
For a fixed pair of classes and a fixed Fourier term, let
$\alpha_z,\beta_w$ denote the original column weights multiplied by
the class indicators and the exponential factors. Both weights are
fixed before $g$ is chosen. Applying Lemma~\ref{l:PL} to the weights
divided by their respective bounds, we obtain, for some $c>0$,
\begin{equation}\label{eq:LS8}
 \begin{aligned}
 &\frac1{D^2\#\mathcal L_K\prod_{i=1}^{m}\#\mathcal P_i}
 \sum_{\substack{\ell\in\mathcal L_K,\ p_i\in\mathcal P_i\ (1\le i\le m)\\
 g=\ell\prod_{i=1}^{m}p_i}}g^3
 \sum_{\substack{z,w\in\Z[\ii]\\
 (x,y)=(u,v)=1}}
      \alpha_z\beta_w\ind_{g^3\mid[z,w]}\\
 &\quad=\biggl(\frac1D
 \sum_{\substack{z\in\Z[\ii]\\(x,y)=1}}\alpha_z\biggr)
 \biggl(\frac1D
 \sum_{\substack{w\in\Z[\ii]\\(u,v)=1}}\beta_w\biggr)
 +O(X^{-c}(\log X)^{O(1)}).
 \end{aligned}
\end{equation}
At each step the scale $P'$ is at least $X^\omega$.
If $m_0$ is the product of the preceding cubes, then
\[
 m_0(P')^6\ll_h G^3 X^{6(\lambda+\nu)}\ll D X^{-\delta}
\]
by \eqref{eq:BA4}. Thus \eqref{eq:PLrange} holds with $c_0=\omega$.
The error in \eqref{eq:LS8} still gives a power saving after summation
over the residue classes, arithmetic terms and frequencies.

Each factor in the main term of \eqref{eq:LS8} is a normalized sum
of $a_z$ or its conjugate over a single residue class, with an
exponential weight. For frequencies $\xi_1,\xi_2$ in the two
coordinates, partial summation in \eqref{eq:SW} introduces a factor
$O((1+|\xi_1|)(1+|\xi_2|))$. For $H\ge3J_1+J_5+J_4$ the modulus
$q=f_r$ is admissible, so each column sum is
$O_H((\log X)^{-H+2J_6})$ uniformly in the retained frequencies.

The constants $J_5,J_6$ have been fixed in terms of $H',J_1,J_2,J_4$.
The number of class pairs, frequencies and arithmetic terms, and
the relevant norms, are then bounded by fixed powers of $\log X$.
Choosing the exponent $H$ in \eqref{eq:SW} last gives the claimed
saving after summing all these contributions. This includes $r=1$,
when the phase is identically one and the other congruence
conditions are unchanged.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:main}]
Fix $H'>0$. Choose $J_1,J_2$ by Proposition~\ref{p:bilinear-reduction}
with $L=H'$, and then $J_4$ by Lemma~\ref{l:intermediate-conductors}.
Lemma~\ref{l:cubic-reduction}, together with
Lemmas~\ref{l:intermediate-conductors} and~\ref{l:logarithmic-conductors},
bounds the weighted sum for row $0$ of \eqref{eq:BA12} by
$O_{H'}((\log X)^{-H'})$. Lemma~\ref{l:large-conductors} gives the
same bound for rows $1,2$.
If $|b_w|\ll(\log X)^{C_b}$, Proposition~\ref{p:bilinear-reduction}
therefore gives
\[
 |\mathcal S|^2\ll_{H'} MDX^{1/3}(\log X)^{2C_b-H'}
                   =X^{4/3}(\log X)^{2C_b-H'}.
\]
The choice $H'>2H+2C_b$ proves \eqref{eq:BA}.
\end{proof}

\section{Proof of the main results}\label{s:mix}

To prove Theorem~\ref{thm:main}, we average the weighted lower bound
in Proposition~\ref{p:weighted-primes} over the admissible dyadic scales
to obtain a bounded weight; and the upper bound is derived from Selberg's sieve.
We then deduce Corollary~\ref{cor:elliptic} from modification of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
With the parameters fixed in Subsection~\ref{s:BAapplication}, let
$J_X=\lfloor\nu \log X/\log 2\rfloor$. We choose the indices $j_i$
independently and uniformly from $\{0,\ldots,J_X-1\}$ for $0\le i\le h$.
For each $\boldsymbol j$ let
\[
          K=2^{j_0} X^\lambda,\qquad P_i=2^{j_i} X^\omega\quad(1\le i\le h).
\]
Since $0\le j_i\log2/\log X<\nu$, the choice of $h,\nu$ in
Section~\ref{s:BA} gives
\[
 \frac16-0.15\delta\le
 \frac{\log S}{\log X}=\lambda+h\omega+\frac{\log2}{\log X}\sum_{i=0}^h j_i
 <\frac16-0.139\delta,
\]
so that \eqref{eq:scales} holds for every choice of the indices.

For $1\le i\le h$, let $\mathcal P_i$ consist of the primes in
$[P_i(1+(i-1)/h),\,P_i(1+i/h))$. The sets are disjoint for distinct
dyadic intervals, and within a single dyadic interval they occupy
disjoint subintervals. The primes
available for $\ell$ lie above all these intervals since
$\omega+\nu<\lambda$. As $h$ is fixed, the prime number theorem
gives the required lower bounds for the sizes of the sets uniformly
in the indices. Denote the resulting weight by $\Omega_{\boldsymbol j}$
and its average by
\[
 \Omega_*=\frac1{J_X^{h+1}}
 \sum_{\substack{\boldsymbol j=(j_0,\ldots,j_h)\in\Z^{h+1}\\
 0\le j_0,\ldots,j_h<J_X}}\Omega_{\boldsymbol j}.
\]

At any given position a prime $p$ can occur at only one scale.
The probability of choosing it there is therefore
$O_h(\log X/(J_X p))\ll_{h,\nu}1/p$. By independence, each ordered
tuple of primes contributes a bounded amount to $\Omega_*$. For
$b\ll X^{1/6}$ the number of such tuples whose product divides it
is bounded in terms of the fixed parameters, since all the primes
are $\ge X^\omega$. Hence
\begin{equation}\label{eq:mix}
                    0\le\Omega_*(b)\ll1\qquad(b\ll X^{1/6}).
\end{equation}

The estimates used before averaging are uniform in the indices.
Indeed, in the proof of \eqref{eq:G} each increment is at most
$\omega+\nu$, and in Proposition~\ref{p:ge} the same exponents
apply throughout after the change of parameter $X_*=K^{1/\lambda}$.
The error in Proposition~\ref{p:I} is uniform because
$\Omega_{\boldsymbol j}(b)\ll (\log X)^{h+1}$ and $S/X^{1/6}\le X^{-\delta/8}$
for every choice of scales. Moreover, the coefficients in
\eqref{eq:zero} are independent of $\boldsymbol j$. It follows from
Proposition~\ref{p:weighted-primes} that \eqref{eq:positivity} holds for all
sufficiently large $X$, uniformly in the indices. Averaging gives
the same lower bound with weight $\Omega_*$.

A rational prime has at most eight representations as a sum of two
squares, counting signs and order. A positive cube in the second
coordinate determines $b$ uniquely, and the first coordinate $a$
is nonzero. Replacing $a$ by $|a|$ thus gives a representation by
positive integers. Writing $\A_{\boldsymbol j}$ for \eqref{eq:A}
with weight $\Omega_{\boldsymbol j}$, we obtain from \eqref{eq:mix}
\[
 \begin{aligned}
 \frac{X^{2/3}}{3\log X}\int_1^2 g_0(t)\dd t
 &\le \frac1{J_X^{h+1}}
 \sum_{\substack{\boldsymbol j=(j_0,\ldots,j_h)\in\Z^{h+1}\\
 0\le j_0,\ldots,j_h<J_X}}
 \A_{\boldsymbol j}(\ind_{\pr})\\
 &\le 8\|F\|_\infty\Big(\sup_{b\ll X^{1/6}}\Omega_*(b)\Big)\Pi_6(X)
 \ll \Pi_6(X).
 \end{aligned}
\]
This proves the lower bound.

For the upper bound it suffices to count pairs $1\le a\le (2X)^{1/2}$,
$1\le b\le (2X)^{1/6}$ for which $a^2+b^6$ is coprime to
$P=\prod_{p\le X^{1/1000},\ p\equiv1\bmod4}p$, since every prime
under consideration occurs among these pairs. For $p\mid P$ the
congruence $a^2+b^6\equiv0\bmod p$ has two solutions in $a$ for each
nonzero $b\bmod p$ and one for $b=0$. Thus for $e\mid P$ the number
of pairs with $e\mid a^2+b^6$ is
\[
     (2X)^{2/3}\prod_{p\mid e}\frac{2p-1}{p^2}
                + O\big(2^{\omega(e)}(X^{1/2}+e)\big),
\]
by counting pairs in each of the $\prod_{p\mid e}(2p-1)$ residue
classes. Lemma~\ref{l:selberg-upper} and Mertens' theorem \cite{Williams} give
\[
 \Pi_6(X)
    \ll X^{2/3}\prod_{p\mid P}(1-1/p)^2
               + X^{1/2}\sum_{1\le e<X^{0.06}}6^{\omega(e)}
    \ll \frac{X^{2/3}}{\log X}+X^{0.56+o(1)}
    \ll \frac{X^{2/3}}{\log X}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:elliptic}]
	By the argument following Theorem~\ref{thm:main}, for each prime $p=27a^2+64b^6$, one may choose the sign of $a$ such that
	$a\equiv1\bmod4$. The elliptic curve
	\[
	E_{a,b}:\quad y^2+y=x^3+b^2x+\frac{a-1}{4}
	\]
	has discriminant
	\[
	\Delta=-64b^6-27a^2=-p.
	\]
	Since this integral Weierstrass equation has squarefree
	discriminant, it is globally minimal. Moreover, $E_{a,b}$
	has multiplicative reduction at $p$ and good reduction
	at every other prime. Hence its conductor is $p$.
\end{proof}

\medskip
\noindent\textbf{AI declaration}

We initiated this project with the idea of adapting the methods for estimating Type II sums developed by OpenAI \cite{OpenAIpredecessors} and L\"u--Wang--Wu	\cite{LWW} to the problem $p=a^2+b^6$.
Through extensive discussions among ourselves and
repeated interactions with ChatGPT, we developed the argument and prepared the first draft of this paper. In particular, ChatGPT assisted in developing parts of the proof, deriving some technical estimates, and checking details of the arguments. We are continuing to revise our manuscript to improve the exposition.

\end{document}